\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=1in]{geometry}
\usepackage{lmodern,microtype}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{parenleftBigg}{0028}
  \pdfglyphtounicode{parenrightBigg}{0029}
\fi
\usepackage{amsmath,amssymb,amsthm,mathtools}
\allowdisplaybreaks
\usepackage{enumitem,booktabs,tabularx,needspace}
\setlist[enumerate]{leftmargin=2.2em,label=\textup{(\roman*)}}
\setlist[itemize]{leftmargin=1.7em}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{DarkRed}{rgb}{.49,.10,.11}
\definecolor{DarkBlue}{rgb}{.07,.20,.46}
\definecolor{Pine}{rgb}{.04,.36,.26}
\usepackage[colorlinks,linkcolor=DarkRed,citecolor=Pine,urlcolor=DarkBlue,
 bookmarksopen,bookmarksnumbered,pagebackref,linktocpage]{hyperref}
\hypersetup{pdfauthor={Kun He and Wenjie Jian},
 pdfsubject={Specialization of periods and monodromy of normal functions},
 pdfkeywords={Hodge theory, period relations, Betti strata, normal functions},
 pdftitle={Period Specialization, Hodge-Generic Points, and Betti Strata}}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\usepackage{thmtools,thm-restate}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\G}{\mathbb G}
\newcommand{\kk}{\overline{\Q}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\et}{\mathrm{\acute et}}

\newcommand{\red}{\mathrm{red}}
\newcommand{\Zar}{\mathrm{Zar}}
\newcommand{\Bet}{S^{\mathrm{Betti}}}
\newcommand{\Deg}{S^{\mathrm{deg}}}
\newcommand{\radU}{R_{\mathrm u}}
\newcommand{\cD}{\mathcal D}
\newcommand{\cH}{\mathcal H}
\newcommand{\cV}{\mathcal V}
\newcommand{\cE}{\mathcal E}
\newcommand{\cO}{\mathcal O}
\newcommand{\gr}{\operatorname{gr}}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\MT}{MT}
\DeclareMathOperator{\Hg}{Hg}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\Aut}{Aut}

\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\CH}{CH}

\DeclareMathOperator{\Span}{span}
\newcommand{\clos}[1]{\overline{#1}^{\,\kk\text{-}\Zar}_{\C}}

\title{Period Specialization, Hodge-Generic Points,\\ and Betti Strata}
\author{Kun He\thanks{Renmin University of China. \texttt{hekun2023@ruc.edu.cn}.}
 \and Wenjie Jian\thanks{Beijing Institute of Technology. \texttt{1120233310@bit.edu.cn}.}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We determine how algebraic relations among periods specialize in smooth projective families over the algebraic numbers. At an algebraic point we take Zariski closures over the algebraic numbers. The closure of one period matrix equals its component of the specialized graph closure exactly when the point is Hodge generic, and the closure of all continuations always equals the entire fiber. This proves two conjectures of Baldi, Binyamini and Urbanik and gives a uniform degree bound for a relation over the residue field detecting any failure. Using Goel's period theorems, we decide genericity and find certified points of bounded field degree in prescribed open semialgebraic sets. Independently, we prove Gao and Zhang's rationality conjecture for all Betti strata of geometric normal functions. We express leaf dimensions through the translation subgroup of geometric monodromy and compute the strata from a filtered connection. The argument keeps the base coordinates throughout, including where the dimension of a period fiber jumps.
\end{abstract}
\section{Introduction}\label{sec:intro}

An algebraic family gives two ways of asking for the equations of a period matrix at an algebraic point $s$. One can specialize the equations of the family. One can also choose a path to $s$, evaluate the periods, and take all algebraic relations among these numbers. Even for a family with constant Hodge flags in flat coordinates the two operations need not agree. For the squaring map on $\G_m$, continuation interchanges the two points of the fiber. In degree zero a single value of the comparison matrix is algebraic, yet the specialized equations allow two values.

Baldi, Binyamini and Urbanik \cite[Conjectures 2.4 and 2.5]{BBU} ask whether, at every algebraic Hodge-generic point, the second operation recovers an irreducible component, and whether the corresponding assertion about relations of any fixed degree holds over the residue field. They prove analytic density for each degree separately. Such a result leaves open what happens at a given point, even if one already knows the point is Hodge generic. They also ask how to produce a point one can certify to be Hodge generic \cite[before Theorem 1.5]{BBU}.

We answer both questions by separating the roles of the point group and the monodromy group. The former describes one value, by the comparison theorem for a single algebraic variety. The latter measures what is added by continuation. The key equality is an equality of groups in one marking,
\[
                     M=M_sN,
\]
where $M$ and $M_s$ are the generic and point Mumford--Tate groups and $N$ is connected algebraic monodromy. It holds even at exceptional points. In particular, to test a proposed point we only have to decide whether its group contains the monodromy of a finite cover.

Our second question concerns a section of a family of intermediate Jacobians. How large is the germ on which its real Betti coordinates stay fixed? Gao and Zhang \cite[Conjecture 7.1]{GZ} ask whether the dimension strata are defined over the number field of the geometric data. A field automorphism need not preserve the real numbers. We replace the local condition by a numerical one on algebraic subvarieties. Here the relevant group is the kernel of monodromy on the pure part of an extension. The same fixed-part argument that gave the product above leaves only this kernel free to move. The proof uses mixed Ax--Schanuel and works independently of the arithmetic comparison results in the first part.

\subsection{Period fibers and a degree test}

Write $\kk\subset\C$ for the algebraic numbers. Let $K\subset\kk$ be a number field with its indicated embedding. Throughout the period results, $S/K$ is smooth, geometrically irreducible and quasi-projective, $f:X\to S$ is smooth projective and $V=R^jf_*\Q$ has rank $n$. Use a $K$-frame of relative de Rham cohomology on a chart, enlarging $K$ to include the frame if necessary. All statements glue in the isomorphism bundle. A Betti basis at a base point and transport along paths give the multivalued \emph{Betti-to-de Rham} matrix $c$. Write $c_s$ for one value. The values at $s$ are $c_s\Gamma$, with $\Gamma$ the monodromy group acting on the right. Let $B$ be the $\kk$-Zariski closure of the graph of all branches, and write $\clos{A}$ for the complex points of the $\kk$-Zariski closure of a set $A$. We take reduced fibers and closures. In the marking of $c_s$ we have $M_s\subset M$, and $s$ is \emph{Hodge generic} if $M_s=M$.

\begin{restatable}[Specialization]{theorem}{specialization}\label{thm:period}
For every $s\in S(\C)$,
\[
           B_s(\C)=\coprod_{\gamma} c_s M(\C)\gamma ,
\]
where one takes representatives for the finitely many distinct cosets $M(\C)\gamma$ with $\gamma\in\Gamma$. These are exactly the irreducible components. If $s\in S(\kk)$, then
\[
       \clos{\{c_s\}}=c_s M_s(\C),\qquad
       \clos{c_s\Gamma}=B_s(\C).
\]
Thus, for algebraic $s$, the closure of one value equals its component exactly at the Hodge-generic points, and the codimension of the point closure in its component is $\dim M-\dim M_s$.
\end{restatable}

In particular, at a Hodge-generic algebraic point \emph{every} relation over $\kk$ vanishes on the unique component containing the chosen value. This gives both conjectures simultaneously for all degrees, reading $c_s$ as a chosen value. Reading it as the set of continuations would give the whole fiber, which need not be irreducible. The single-value equality is Goel's theorem \cite[Theorem 1.5(2)]{KZ}. The assertion about the family includes a uniform converse.

\begin{theorem}[A residue-field witness]\label{thm:degree}
Suppose $n,j>0$ and set
\[
 b=\max\{1,\lfloor n/2\rfloor\},\qquad
 L(n,j)=\max\{4,\lfloor b^{b/2}j^{b-1}\rfloor\}.
\]
For every non-Hodge-generic $s\in S(\kk)$ and every choice of $c_s$, there is a homogeneous polynomial $R\in K(s)[X_{ab}]$ of degree at most $L(n,j)$ such that $R(c_s)=0$ and $R$ is nonzero as a function on \emph{each} component of $B_s$. Degree four suffices when every irreducible complex constituent of the point Hodge group is self-dual. If $n=0$ or $j=0$, every point is Hodge generic.
\end{theorem}

The bound sharpens the degree obtained directly from Pineda Montoya's recognition theorem \cite[Theorem 6.2]{PM} by estimating all the minors in a relation together. We also give a separate proof with the larger bound $n(jn^2)^{n^2}$, and obtain small equations for the entire point coset over a controlled extension. For the Legendre curve at parameter $-1$, degree one suffices over $\Q(i)$ but the minimum over $\Q$ is two, as we show at the end of \Cref{sec:periods}.

\subsection{Deciding and finding Hodge-generic points}

Allow now an arbitrary quasi-projective morphism $f:X\to S$ over $K$, still with $S$ as above. We use ordinary cohomology in a specified degree $j\ge 0$, with its mixed Hodge structure. For this generality one must first specify where it varies in a local system. Following \cite[\S6.1.2]{BBU}, we work on a dense open with a locally trivial topological family and an admissible variation. Inputs are finite equations over number fields, with exact algebraic numbers and specified embeddings. Open targets are nonempty relatively Euclidean open semialgebraic sets in complex affine charts given over the real algebraic numbers, for instance intersections with rational balls.

\begin{restatable}[Decision and search]{theorem}{searchpoints}\label{thm:algorithm}
There is a deterministic Turing algorithm that finds such a dense $K$-open $S^\circ$ and decides for any $s\in S^\circ(\kk)$ whether $s$ is Hodge generic. For a smooth projective family one may take $S^\circ=S$. Given an open target in $S(\C)$ the algorithm finds a Hodge-generic algebraic point of $S^\circ$ in it. For a dominant rational map $S\dashrightarrow\A^{\dim S}_K$ of degree $D$ supplied as input, it can require
\[
 [K(s):K]\le
 \begin{cases}
 D& K\not\subset\R,\\
 2D& K\subset\R.
 \end{cases}
\]
One can also compute a suitable map and its degree from $S$.
\end{restatable}

The result gives a yes-or-no test for individual candidates. Baldi, Binyamini and Urbanik prove density with bounded field degree and give an effective method returning a finite set in which an arbitrarily high prescribed fraction is generic \cite[Theorems 1.3, 1.5 and 6.4, Corollary 6.7]{BBU}. The factor two here permits approximation at a real embedding by points with nonreal coordinates. Already for the identity projection of the affine line over $\Q$, rational points miss a neighborhood of $i$.

\subsection{Betti strata}

Let $S$ now be a complex quasi-projective variety. Consider an admissible normal function $\nu$ with associated extension
\begin{equation}\label{eq:extension}
                 0\longrightarrow V\longrightarrow E
                    \longrightarrow \Q(0)\longrightarrow 0
\end{equation}
after rationalization. Here $V$ is polarizable of weight $-1$, with integral lattice $V_\Z$. Locally $\nu$ is a section of $V_\C/(F^0V_\C+V_\Z)$. Identifying this real torus with $V_\R/V_\Z$ gives local leaves by fixing a real flat coordinate. Let $\Bet(t)$ consist of points at which the graph meets the leaf through it in local complex dimension at least $t$. On singular bases we use local systems with holomorphic flags, admissible on smooth algebraic restrictions as specified in \Cref{sec:leaves}.

For any nonempty irreducible closed $Y\subseteq S$, write $N_Y$ for connected algebraic monodromy of $E$ on the smooth locus of $Y$. Put
\[
 U_Y=\ker(N_Y\longrightarrow\GL(V)),\qquad u(Y)=\tfrac12\dim U_Y.
\]
For integers $r\ge1$ and $h\ge0$, set
\begin{equation}\label{eq:T}
 T_{r,h}=\bigcup_{\substack{Y\subseteq S\ \mathrm{irreducible,\ closed}\\
                 \dim Y\ge r,\ \dim Y+h-u(Y)\ge r}}Y .
\end{equation}

\begin{theorem}[Monodromy and leaf dimensions]\label{thm:leaves}
All $T_{r,h}$ are Zariski closed. For $t\ge1$ we have $\Bet(t)=T_{t,0}$, and $\Bet(0)=S$. Under the hypotheses of \cite[\S6]{GZ}, namely $\dim S>0$ and finite fibers of the mixed period map, Gao and Zhang's degeneracy locus $\Deg(t)$ equals $T_{1,t}$ for $t\ge0$. Equations for these reduced loci can be computed given the algebraic filtered flat bundles, maps in \eqref{eq:extension} and base charts over an effective number field, on a finite smooth algebraic stratification if needed.
\end{theorem}

The condition $\dim Y\ge r$ matters. Without it, singletons would enter the formula for degeneracy when $t\ge1$. For a constant extension $u(S)=0$ on an irreducible base, even when its class has infinite order.

\begin{theorem}[Descent]\label{thm:descent}
In the geometric setting of \cite[\S7]{GZ}, suppose $S$, the smooth projective family $X/S$ of relative dimension $d$, its relative polarization $\mathcal L$ and its family of homologically trivial cycles $Z$ of codimension $1\le p\le(d+1)/2$ are defined over a number field $K$. Assume
\[
           c_1(\mathcal L_s)^{d+2-2p} Z_s=0
                         \quad\text{in }\CH^{d+2-p}(X_s)
\]
on every geometric fiber. Use the associated admissible primitive Abel--Jacobi normal function. Then every $T_{r,h}$ descends to $K$. In particular, all Betti strata and, under the finite-fiber hypothesis above, all degeneracy loci are defined over $K$.
\end{theorem}

This proves \cite[Conjecture 7.1 and the expectation following it]{GZ}. We use the flat cycle convention of \cite[\S C.5]{GZold} and \cite[\S2]{GZht}. In codimension zero homological triviality forces the coefficient of each fiber component to vanish. The statement then holds with $V=0$ and $u(Y)=0$. Descent is for the reduced locus as a whole. Its geometric components may be permuted. We prove it without assuming that equations for the filtered connection of the extension have already been computed over $K$.

\subsection{Proof overview and related work}

\paragraph{From a point to a fiber.}
On a level cover, finitely many generic Hodge tensors define a torsor with fiber $c_s M$. Its descent to $\kk$ follows from the single-point theorem and the algebraicity of the fixed part. This supplies an upper bound even at points where specialization of a general set of equations might introduce extra components. Conversely, at an algebraic $s$ we translate the point coset by all level monodromies. Taking their closure appends $N$, and the product formula fills the whole torsor. The distinct translates downstairs account for disconnected monodromy. Density of ordinary algebraic points suffices to pass to complex fibers.

\paragraph{Turning tensor recognition into equations.}
In the pure case an extra Hodge tensor can be taken in a bounded positive tensor power. Its coordinates in a Betti basis are rational, but its de Rham coordinates need not lie in $K(s)$. We ask only that the transformed tensor lie in a step of the Hodge filtration, which \emph{is} defined over $K(s)$. If this condition held on a whole component, a rational orbit span would lie in the middle filtration step. Hodge symmetry would make it entirely of middle type throughout the family. This rules out each component separately. This use of flag equations builds on \cite[Lemmas 5.6--5.8 and proof of Theorem 6.4]{BBU}. Recognition by short tensor words \cite{PM} and generation of coniveau spaces on products \cite{PMfil} concern the tensors themselves. Here we need one equation over a specified field separating a value from every component.

\paragraph{Finite tests.}
The containment $N\subseteq M_s$ is decided on a finite generating set of a congruence subgroup of monodromy. To compute $M_s$, we calculate a joint ideal of relations among actual integrals, translate its zero set to the identity, then pass to the appropriate subquotient in Betti coordinates. This uses Goel's results \cite{KZ} based on arithmetic tensor geometry and the finite-precision comparison theorem of OpenAI \cite{EZ}. No presentation of an arbitrary singular fiber's periods is part of the input. The field degree guarantee uses Hilbert irreducibility and the dyadic comparison in \cite{MT2}. The existence proof uses a finite Galois quotient whose order the search never needs. These are computability statements. They provide no polynomial running-time or practical height bound.

It is useful to distinguish a related computational problem. Goel proves that the atypical Hodge locus of a pure geometric variation is a finite union of atypical special subvarieties over a smooth complex base \cite[Theorem 1.1]{Strong}. For path-geometric triples and input subvarieties over $\kk$, his algorithm in \cite[Theorem 2.2]{Mixed} lists subvarieties optimal for flag-orbit dimension minus base dimension, given a valid finite comparison record, a level map and an embedding. The decision problem here includes a drop of the point group even when it is typical, and starts from the equations of the morphism.

\begin{table}[tb]
\centering\small
\renewcommand{\arraystretch}{1.12}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.21\linewidth}>{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{.32\linewidth}@{}}
\toprule
Task & Input beyond the base & Output\\
\midrule
Genericity & Family, degree $j$, algebraic point on the good open & Decision in a marked fiber\\
Bounded search & Family, $j$, open target and finite projection on a dense open & Certified point of bounded field degree\\
Degree test & Point ideal and monodromy as in \Cref{prop:extract} & A separating equation if one exists\\
Betti strata & Filtered algebraic connection and extension maps & Reduced equations for $T_{r,h}$\\
\bottomrule
\end{tabularx}
\caption{Input requirements for the four computational tasks. The last row requires no period-relation computation.}\label{tab:input}
\end{table}

\paragraph{Retaining the source in a leaf calculation.}
A leaf germ can have a positive-dimensional image under a period map whose fiber also has positive dimension at the point. Adding the two dimensions may overcount. We give an example for \cite[(3.4), (4.3)]{GZ} in \Cref{sec:boundaries}. We instead keep the germ in the graph over the original base. Its Zariski closure on the base is a variety $Y$. Fixing the real lift of $1$ in \eqref{eq:extension} determines the mixed flag from the pure one. By mixed Ax--Schanuel \cite{GK,Chiu}, the loss in available flag dimension costs the germ at least $u(Y)$ dimensions inside $Y$. In the other direction, modulo $U_Y$ the real lift is flat by the fixed-part theorem. Exactly $u(Y)$ scalar equations suffice on a smooth open of $Y$.

Allowing up to $h$ free complex parameters in the lift handles degeneracy as well. Complex parameters permit elimination. Restricting to orthonormal frames on the conjugate filtration gives compactness at a limit point. Showing that the two choices give the same locus yields a closedness proof independent of the fiber calculation in \cite{GZ}. Our argument draws on Gao and Zhang's weak-domain analysis \cite[Proposition 4.6]{GZ}, Ge's descent for abelian schemes with level \cite[Proposition 8.1]{Ge} and Nguyen-Dang's complex incidence method for semiabelian schemes \cite[\S6]{ND}. The algebraic leaf computation uses the tangent procedure of \cite{BN,BD,BU}. Finally, conjugation preserves $u(Y)$ by comparison with \emph{geometric} \'etale monodromy, even for $Y$ with transcendental coefficients.

\paragraph{Organization.}
\Cref{sec:monodromy} gives the common fixed-part argument. \Cref{sec:periods,sec:points} prove the period and point results. The second part starts in \Cref{sec:leaves} and uses only the classical material of \Cref{sec:fixed}. \Cref{sec:descent} gives equations and descent. \Cref{sec:boundaries} treats the dimension formulas and the limits of the arithmetic assertions. Appendices~\ref{app:alternative} and~\ref{app:coho} supply alternate degree bounds and the effective cohomology construction.

\section{The fixed part and the point group}\label{sec:monodromy}

We first record the group identity used throughout. It belongs to classical Hodge theory. Only after deriving it do we specify the arithmetic inputs to the first part.

\subsection{Markings and fixed vectors}\label{sec:fixed}

Over a connected smooth complex quasi-projective base we use admissible rational variations of mixed Hodge structure with polarizable weight gradeds, an invariant full lattice and quasi-unipotent local monodromy at infinity. All groups are algebraic over $\Q$ unless indicated otherwise. We work with the image of the Mumford--Tate group on the specified space. Thus if a Tate line is added for a tensor construction, we project away this extra factor in the final representation. The Mumford--Tate group of a subquotient in the tensor category is the image in its subquotient representation. Indeed, the subgroup acting on the subquotient has in every tensor construction exactly the subobjects of the generated full tensor category. Equivalently one can take the smallest rational algebraic group containing the two-dimensional torus action $(z,w)|_{I^{p,q}}=z^p w^q$ given by the functorial Deligne splitting. Indeed a rational subspace of any tensor construction is stable under this action precisely when it is the sum of its intersections with the splitting pieces after complexification, equivalently when it is a sub-mixed Hodge structure by the splitting criterion. The latter description gives connectedness, since the conjugates under field automorphisms of a connected torus generate a connected group. We use strictness of morphisms for both filtrations and the tensor splitting as in \cite[Lemma 1.2.11 and Theorem 2.3.5]{DelII}.

Take a flat marking on the universal cover. With $\Q(1)$ adjoined, the group is the stabilizer of all rational Hodge vectors in tensor constructions. To see why adjoining the line suffices, realize a rational subgroup as the stabilizer of a line by the polynomial construction of \Cref{app:alternative}. A stable line is a one-dimensional Hodge structure, hence becomes a Hodge vector after a Tate twist. The group of a very general point is the pointwise stabilizer of the tensors that are Hodge everywhere in this marking. In fact, the condition on each rational tensor is analytic, given by membership in $W_0\cap F^0$. There are countably many tests. The tensors passing them generically are permuted by continuation. Consequently every $M_s$ lies in $M$, and $\Gamma$ normalizes $M$. Finite covers and restriction to dense Zariski opens preserve the generic group with compatible markings.

We recall how we use the fixed-part theorem. For a variation $A$ on $S$, the monodromy invariants form a constant subvariation. In the mixed Hodge module description \cite[Theorem 3.27, the following algebraic remark and \S4]{Saito}, $H^0(S,A)$ carries a mixed Hodge structure. The adjunction map from this constant object to $A$ evaluates global flat sections. On underlying local systems it is injective in every fiber and has exactly the invariant image. This also shows that the inclusion is algebraic for the associated filtered connections. In particular a global flat vector which is Hodge at one point is Hodge at every point. These statements apply on finite \'etale covers as well.

Let $\Gamma_4$ be the kernel of reduction modulo $4$ on the chosen lattice. A Tate summand has trivial geometric monodromy. We give the fixed-part argument explicitly, following \cite[Lemma 6.3]{EZ} for the level convention. It will be useful that no genericity assumption on $s$ occurs.

\begin{lemma}[Product with the fixed part]\label{lem:product}
In a common marking, $N=\overline{\Gamma_4}^{\,\Zar}$ is the identity component of the Zariski closure of $\Gamma$, is normal in $M$, and satisfies
\begin{equation}\label{eq:product}
                         M=M_sN \qquad(s\in S(\C)).
\end{equation}
In particular $s$ is Hodge generic if and only if $\Gamma_4\subseteq M_s$.
\end{lemma}

\begin{proof}
First include the Tate line. For $g\in\Gamma_4$, every eigenvalue is in $1+4\overline{\Z}_2$ under a dyadic embedding, since $(g-I)/4$ preserves the lattice. This multiplicative group is torsion-free by the $2$-adic logarithm. The character group of the diagonalizable part of the cyclic closure is generated by the eigenvalues, and the unipotent part is connected in characteristic zero. The cyclic closure is therefore connected. All these closures lie in the identity component of $\overline{\Gamma}^{\,\Zar}$, and finite index gives the assertion about $N$.

The space of generic Hodge vectors in any tensor construction is stable under $\Gamma$ and injects into $\gr^W_0$ by strictness. Its image has type $(0,0)$ and inherits a positive definite form from a flat polarization. Preservation of this form and a lattice makes the action finite, so $N$ acts trivially. Thus $N\subseteq M$.

Choose a rational line with stabilizer $N$ in a tensor construction of the marked space. Concretely, take the space of all matrix polynomials vanishing on $N$ up to a degree containing defining equations in the invertible locus, act by right translation, and take its determinant line. Evaluating at the identity proves the stabilizer assertion. On the level cover the lattice on this line is preserved, so the action is by signs and hence trivial by connectedness. Let $C$ be the whole invariant space of this construction. By the fixed-part theorem $C$ is constant. It is stable under $M$ at a very general fiber, and the kernel on $C$ is exactly $N$, since acting trivially on $C$ fixes the chosen line. In particular $N$ is normal in $M$. Both $M$ and $M_s$ map onto $\MT(C)$ by the subobject property. These are the same image in the given marking by constancy, proving \eqref{eq:product}. Projection off the Tate line gives the result on the original space, and taking the closure of $\Gamma_4$ proves the last assertion.
\end{proof}

For later use, the monodromy on any polarizable pure graded piece is reductive by semisimplicity \cite[Theorem 4.2.6 and its footnote]{DelII}. In particular, for \eqref{eq:extension} the kernel on $V$ is a vector subgroup of the translations $V$. It equals $\radU N$ because the image is reductive. These conclusions apply separately to every smooth restriction.

\subsection{Arithmetic results used for periods}\label{sec:inputs}

We state the consequences needed from the comparison literature. The base for the first input is a \emph{point}. The only coefficient fields for the periods below are algebraic over $\Q$.

\begin{enumerate}
\item \emph{Point orbit.} For an algebraic pair over $\kk$ and its $j$th rational cohomology $W$, let $P$ be the comparison from Betti to algebraic de Rham cohomology, in rational and algebraic bases respectively. By \cite[Theorem 1.5(2) and Theorem 5.2(4)]{KZ},
\begin{equation}\label{eq:point}
                       \clos{\{P\}}=P\MT(W)(\C).
\end{equation}
The same statement holds for full cohomology with a Tate line adjoined. It applies jointly to finitely many degrees of different varieties by using their disjoint union and the block projections. Indeed, projection of the orbit is the orbit of the image group and is closed in the target isomorphism space. Continuity gives containment of the projected orbit in the closure of the projected point over $\kk$, and the reverse containment follows by descent of the closed image.
\item \emph{Relations among integrals.} For a finite list of absolutely convergent integrals of rational functions over real semialgebraic domains with real algebraic data, we use the Turing algorithm of \cite[Theorems 1.2, 7.3 and Proposition 8.1]{KZ}. It computes the reduced Gr\"obner basis of the complete relation ideal over $\kk$ in lexicographic order. Complex numbers are treated by their two parts. For a bounded semialgebraic integrand on a bounded domain, its integral is the difference of the volumes under its positive and negative parts. Thus the same algorithm applies to the chain integrals in \Cref{app:coho}.
\item \emph{Dyadic inclusion.} For $W=H^j(Y,\Q)$ with $Y$ quasi-projective over a number field $F\subset\C$, the identity component of the algebraic Galois image on $W_{\Q_2}$ is contained in $\MT(W)_{\Q_2}$ under comparison. This is the inclusion from \cite[Theorem A]{MT2} for the cohomology motive of $(Y,\varnothing)$, projected off the Tate line. We use it only for the explicit field degree guarantee. No odd-prime hypothesis enters.
\end{enumerate}

The first two inputs are proved in \cite{KZ} using, in particular, the finite-precision comparison of \cite[Theorem 7.6]{EZ}. The geometric presentation required there is material. For the algorithm it suffices to apply \eqref{eq:point} to smooth affine cohomology and Tate lines and to use geometric maps on subquotients. For family specialization we apply \eqref{eq:point} to smooth projective algebraic fibers. We do not require a comparison theorem for an arbitrary period domain. The equality in \eqref{eq:point} concerns the Hodge group data of the realization and makes no assertion that all Hodge classes are algebraic cycles.

\section{Specialization and bounded equations}\label{sec:periods}

We compare one fiber of the graph with a finite union of homogeneous spaces. We then separate a point orbit from those spaces by an equation in the entries of the matrix, with coefficients in the field of the fiber.

\subsection{The whole graph fiber}

\specialization*

\begin{proof}
We construct a closed family $B'$ with the asserted fibers. The two inclusions in $B=B'$ use different properties of the comparison.

\paragraph{An algebraic upper bound.}
Take the connected finite \'etale cover $S'\to S_{\kk}$ corresponding to level four. The finite topological cover is algebraic and descends to $\kk$ by Riemann existence and invariance of the geometric fundamental group in characteristic zero. In the present smooth projective case it can equally be obtained by taking a connected component of the frame cover of the torsion-free $2$-adic cohomology lattice modulo $4$. Add $\Q(1)$ to $V$. Choose finitely many generic rational Hodge tensors cutting out the joint generic group in the block general linear group. Finiteness follows from Noetherianity. These tensors extend as single-valued flat tensors on $S'$ by the proof of \Cref{lem:product}.

Their comparison sections are algebraic over $\C$ by the fixed-part description of the algebraic Gauss--Manin connection. We claim that each is defined over $\kk$. At any $x\in S'(\kk)$ a tensor $v$ of this list is fixed by the joint point group. The map $P\mapsto P\cdot v$, regular over $\kk$ on the block isomorphism space, is constant on the joint point coset. By \eqref{eq:point} this coset is defined over $\kk$, so evaluation on a $\kk$-point of it shows that the constant value is algebraic. For a global algebraic horizontal section, one such initial value suffices. Each $\sigma\in\Aut(\C/\kk)$ gives another algebraic solution of the same connection with the same initial value, since the algebraic connection is defined over $\kk$. Analytic uniqueness on the connected cover identifies the two. This proves the claim.

Require a block isomorphism to take each selected tensor to its comparison section. These are closed equations over $\kk$. Over a simply connected analytic patch the solutions are the comparison times the joint generic group. Forgetting the Tate block gives a constructible image, locally the translate $c_x M(\C)$. It is analytically closed in the isomorphism bundle, hence Zariski closed. Indeed a constructible subset of a complex variety contains a Zariski dense open of its closure, which is analytically dense there. This observation also shows that the closed image is defined over $\kk$ by taking the scheme-theoretic image with reduced structure.

Push down by the finite cover, obtaining $B'$. Its fibers are the stated finite unions, since the sheets account for $\Gamma/\Gamma_4$ and $\Gamma_4\subset M$. Every actual branch lies in $B'$, whence $B\subseteq B'$.

\paragraph{Filling the proposed fibers.}
For $s\in S(\kk)$ the point statement follows from \eqref{eq:point}. Write $C_s=\clos{c_s\Gamma}$. Right translation by rational matrices is defined over $\kk$, so for every $\eta\in\Gamma_4$ and $\gamma\in\Gamma$,
\[
     c_sM_s(\C)\eta\gamma\ \subseteq\ C_s\ \subseteq\ B_s(\C).
\]
Fix an element of $M_s(\C)$ and take the complex Zariski closure in $\eta$. By \Cref{lem:product} this gives
\[
 c_s M(\C)\gamma=c_s M_s(\C)N(\C)\gamma\subseteq C_s.
\]
Thus $B'_s(\C)=C_s=B_s(\C)$ at all algebraic points.

In a small analytic patch, hold the marking, $\gamma$ and an element of $M(\C)$ fixed and let algebraic points tend to an arbitrary complex point. Such approximation follows, for example, from local \'etale coordinates over $\kk$. Closedness of $B$ gives $B'\subseteq B$. This rules out extra fiber components even over transcendental points. Since $M$ is connected, its translates are irreducible, and two of the cosets coincide or are disjoint. The dimension and genericity assertions follow from $M_s\subseteq M$ and connectedness.
\end{proof}

\begin{example}[A disconnected fiber]\label{ex:square}
For $z\mapsto z^2$ on $\G_m$ take the two point indicators as Betti basis and $1,z$ as de Rham basis in degree zero. Evaluation of these functions at $\sqrt{s},-\sqrt{s}$ has matrix
$\left(\begin{smallmatrix}1&\sqrt{s}\\1&-\sqrt{s}\end{smallmatrix}\right)$.
Its inverse is a choice of $c_s$. The other value exchanges the columns of $c_s$. Both Hodge groups and Mumford--Tate groups are trivial. At an algebraic $s$ the two distinct singleton components are both defined over $\kk$.
\end{example}

\subsection{A short tensor and an equation over the residue field}

For a polarizable pure structure $W$, denote by $\Hg(W)$ the connected rational group generated by the Hodge circle. A rational tensor of pure weight $2a$ is fixed by this group exactly when it has type $(a,a)$. In positive weight the Mumford--Tate group is the product of the scalars and the Hodge group. For the family in \Cref{thm:period} write $G_s=\Hg(V_s)$ and $G$ for its very general counterpart. Then $G_s\subseteq G$ and $\Gamma$ normalizes $G$. For instance one can take the connected kernel of the polarization multiplier in $M_s$ and in $M$, since the Hodge circle preserves the polarization and the scalars have nontrivial multiplier. The monodromy preserves the flat polarization.

\Needspace{4\baselineskip}
\begin{lemma}[A positive tensor]\label{lem:short}
If $M_s\subsetneq M$ and $n,j>0$, there are $1\le a\le L(n,j)$ with $aj$ even and a rational $w\in V^{\otimes a}$ fixed by $G_s$ and moved by $G$. Under the self-duality assumption of \Cref{thm:degree} one may take $a\le4$.
\end{lemma}

\begin{proof}
Consider the Hodge case of \cite[Theorem F and Theorem 6.2]{PM} with one letter, the full $H^j$ of the smooth projective fiber. The identity component of the pointwise stabilizer of the $G_s$-invariants in mixed words in $V,V^\vee$ of even signed weight is $G_s$ when words through the following length are used. Discard self-dual types and retain one irreducible constituent of each remaining dual pair. If their number is $q>0$ and their total dimension is $b_0$, the length is $\max\{4,b_0^q j^{q-1}\}$. For $q=0$ it is four. The polarization identifies the $G_s$-module $V$ with its dual, so $q\le b_0\le\lfloor n/2\rfloor$ in the first case. This already gives the lemma with $b^b$ in place of $b^{b/2}$. The sharpened recognition estimate in \Cref{lem:hadamard} gives the stated length.

Since $G$ is connected and $G_s\subsetneq G$, some invariant in this list is moved by $G$. Both groups are rational, so the invariant can be taken rational by base change of the invariant spaces. Replace every dual slot using the flat polarization. This is equivariant for both Hodge groups. The resulting positive word has the same length, and the change in weight is even. The empty word cannot detect a difference.
\end{proof}

\begin{proof}[Proof of \Cref{thm:degree}]
Set $F=K(s)$ and $p=aj/2$. In the given bases write the equations
\begin{equation}\label{eq:flag}
                 X^{\otimes a} w\in F^p\bigl(\cH_s^{\otimes a}\bigr),
                 \qquad \cH_s=H^j_{\dR}(X_s/F).
\end{equation}
Here the argument $X$ denotes a matrix. The equations have coefficients in $F$, are homogeneous of degree $a$, and hold at $c_s$. We check that on each component at least one has a nonzero restriction.

Suppose all the equations hold on $c_sM(\C)\gamma$. Moving back to the Betti space gives
\[
 U=\Span_\C\{m\cdot(\gamma\cdot w):m\in M(\C)\}
                   \subseteq F_s^p V_\C^{\otimes a}.
\]
This is a rational subrepresentation. Indeed the coefficients of the coaction on $\gamma\cdot w$ over $\Q$ span it after extension of scalars. All marked flags are in a single $M(\C)$-orbit \cite[Lemma 6.2]{EZ}. In this pure case one can also see this by taking the Hodge cocharacters in $M_\C$. Up to conjugacy they lie in a fixed maximal torus, and the bounded exponents in a faithful representation allow only finitely many choices. The corresponding flag orbits are projective homogeneous spaces, hence closed. A connected marked image lies in one of them. Thus $U$ lies in $F^p$ at a very general point as well. Rationality puts it also in $\overline{F^p}$, and purity of weight $2p$ makes all its rational vectors of type $(p,p)$. The generic Hodge group fixes $\gamma\cdot w$, contradicting \Cref{lem:short} since $\gamma$ normalizes $G$.

For each of the finitely many components the linear combinations of the equations that vanish identically there form a proper $F$-linear subspace of the coefficient space. Their union cannot exhaust it because $F$ is infinite. Any combination outside this union is the required $R$. The zero space and type $(0,0)$ give the two vacuous cases.
\end{proof}

\subsection{Extracting a witness from a relation ideal}

The proof above selects a short tensor existentially. A calculation in a finite-dimensional polynomial space suffices to find a polynomial, without finding the tensor.

\begin{proposition}\label{prop:extract}
Fix $s\in S(\kk)$. Suppose the relation ideal $I_s$ of $c_s$ over $\kk$, generators of $\Gamma$ in the same basis and the field $F=K(s)$ are given. In every fixed homogeneous degree one can compute the space of $F$-relations on the point and, for each sheet of the level cover, its subspace vanishing on the corresponding component. In the setting of \Cref{thm:degree} one can output a witness within the stated bound whenever the point is exceptional.
\end{proposition}

\begin{proof}
Use the given invariant lattice, or enumerate rational bases until the generators and their inverses are integral in one. A full invariant lattice exists by geometric origin. With this choice the finite reduction and the generators of the kernel are computed as in \Cref{sec:good}. Work in the space $W$ of polynomials homogeneous of the chosen degree. Intersect $I_s$ with $W$ by linear reduction modulo a Gr\"obner basis, using an auxiliary inverse determinant coordinate if necessary. Let $J_0=I_s\cap W$ and iterate
\[
 J_{i+1}=J_i\cap\bigcap_{g\in A}\rho(g)^{-1}J_i,
 \qquad (\rho(g)f)(X)=f(Xg),
\]
where $A$ is a finite symmetric generating set of $\Gamma_4$. At the first equality the sequence has reached the space vanishing on $c_s\Gamma_4$, since step $i$ tests all words of length at most $i$. By the proof of \Cref{thm:period} the closure over $\kk$ of this set is $c_sM(\C)$. For each representative $\gamma$ of $\Gamma_4\backslash\Gamma$, pull the stable subspace back by $\rho(\gamma)$ and intersect with $J_0$. Repetitions of components are harmless. Restrict all these linear systems to $F$ by expanding coefficients in a basis of a finite extension of $F$. In degrees $1$ through the bound, check whether every forbidden subspace is proper in the point relation space. As soon as this happens, enumerate $F$-vectors until one avoids them all. The proof of \Cref{thm:degree} guarantees success in some degree for a non-generic point.
\end{proof}

The marked comparison input can be given by a joint list of integrals and rational operations on them. For a smooth projective fiber one can choose an $F$-basis by the affine bundle computation in \Cref{app:coho}. A change to any other specified $F$-basis uses its change-of-basis matrix. This is a stronger input convention than the one needed merely to decide genericity.

\subsection{An example where the coefficient field changes the degree}

Consider the smooth projective Legendre curves
\[
            E_\lambda:\quad y^2=x(x-1)(x-\lambda),\qquad
            \lambda\in\A^1\setminus\{0,1\},
\]
over $\Q$, in degree one. At $\lambda=-1$ there is a linear witness over $\Q(i)$, whereas the minimum witness degree over $\Q$ is two.

First, the generic group is $\GL_2$. The Hodge circle lies in $\mathrm{SL}_2$. A proper connected reductive subgroup of $\mathrm{SL}_2$ containing this circle must be a torus, since a nonzero semisimple Lie subalgebra already has dimension at least three. In the torus case the rational commutant in $\End(\Q^2)$ has dimension two, as one sees after diagonalization. A nonscalar rational matrix in it preserves the Hodge line. Each such matrix has at most two invariant complex lines, giving only countably many possibilities in a fixed marking. The marked Hodge line varies nontrivially on a disk with a fixed integral marking, since it determines the complex elliptic curve by its period ratio and the invariant
\[
              256(1-\lambda+\lambda^2)^3/
                            \bigl(\lambda^2(1-\lambda)^2\bigr)
\]
is nonconstant. Indeed the cubic has discriminant $\lambda^2(1-\lambda)^2$ and its linear coefficient after removing the quadratic term is $-(1-\lambda+\lambda^2)/3$, giving the displayed $j$-invariant. Thus generically the Hodge group is $\mathrm{SL}_2$, and adjoining scalars gives the claim. In particular $B_{-1}=\GL_2$.

The automorphism $(x,y)\mapsto(-x,iy)$ at $-1$ squares to inversion. In a rational basis $e,Je$ its action on Betti cohomology is $J=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$. Its de Rham action $A$ over $\Q(i)$ satisfies $\overline A=-A$ in a rational frame, because conjugating the automorphism gives its inverse. Hence $A/i$ is a rational involution with eigenvalues $1,-1$ by comparison with $J$. Choose a rational basis with $A=\operatorname{diag}(i,-i)$, extending this frame locally over $\Q$. The point group commutes with $J$ and contains the scalars and the one-dimensional Hodge circle after algebraic closure. It is therefore the full two-dimensional centralizer of $J$. By \eqref{eq:point} the point closure is the invertible solution set of $XJ=AX$, namely
\[
                      \left\{\begin{pmatrix}a&ia\\ b&-ib\end{pmatrix}
                                        : a,b\in\C^\times\right\}.
\]
The relation $X_{12}-iX_{11}=0$ has degree one. No nonzero affine linear equation over $\Q$ holds for all independent $a,b$, since $1,i$ are rationally independent. But $X_{12}^2+X_{11}^2$ vanishes on this coset and is nonzero at the identity. This gives the asserted minimum.

\section{Testing a point and finding one}\label{sec:points}

The decision algorithm computes topological monodromy of the family and an algebraic group for one fiber. The degree bound uses an arithmetic representation solely in the proof of termination.

\searchpoints*

\paragraph{Input conventions.}
A number field is specified by a defining polynomial and an isolating box for the chosen root. Algebraic numbers may equivalently be given by minimal polynomials and isolating boxes, with all embeddings compatible inside $\C$. We use finite equations and inequations in affine or projective charts, regular maps on finite covers by such charts, and exact integer encodings of indices and exponents. For a quasi-projective morphism one may supply a relative locally closed projective embedding, or use quasi-projective coordinates and the graph. The target is given by a finite Boolean formula in polynomial inequalities on real and imaginary parts in a specified chart. We assume the stated geometric hypotheses. Tests of ideal membership, radical, dimension, smoothness and irreducibility, operations on number fields, and quantifier elimination over algebraically or real closed fields are understood as exact algorithms.

\begin{proposition}[One fiber in a specified marking]\label{prop:compute}
For a quasi-projective variety $Y/\kk$ given by equations, one can compute equations for $\MT(H^j(Y,\Q))$ in the Betti basis obtained from a semialgebraic triangulation, or in any basis related to it by a given rational change of coordinates.
\end{proposition}

We prove \Cref{prop:compute} in \Cref{app:coho}. The principal point is that a compatible Betti subquotient can be computed before evaluating any integral. The following proof isolates how it is used.

\begin{proof}[Proof of \Cref{thm:algorithm} assuming \Cref{prop:compute}]
Choose the open of \Cref{sec:good}. For a candidate $s$ compute monodromy generators $g_1,\ldots,g_a$ at level four as below. Use \Cref{prop:compute} on $X_s$ in this very basis to find equations for $M_s$. Return yes exactly when all $g_i$ satisfy all the equations, by \Cref{lem:product}. Equivalently, when the period ideal itself is available, check $F(Xg_i)\in I_s$ for each of its generators $F$, using $z/\det g_i$ for $z=(\det X)^{-1}$. The translated point lies in $c_sM_s$ exactly when $g_i\in M_s$.

Enumerate algebraic points by finite encodings, discarding those outside the good open or target and, when applicable, those exceeding the specified field degree. Each test terminates, including the degree test by compositum arithmetic. Apply the decision procedure successively, returning the first yes. For unrestricted search the density theorem \cite[Theorem 1.3]{BBU} suffices, since the target meets every dense open. For restricted search \Cref{lem:bounded} supplies a successful candidate. A suitable projection can be obtained by selecting a transcendence basis from affine coordinates, using separability in characteristic zero. Compute the generic fiber degree by linear algebra in its finite coordinate algebra over the rational function field. Restricting to a dense open of source and target makes this map finite \'etale.
\end{proof}

\subsection{An effective domain and topological transport}\label{sec:good}

If the family is smooth projective we use the whole base by proper smooth local triviality. For a general family, take a relative projective closure and mark its boundary. Stratify the closure by smooth complex algebraic Whitney strata compatibly with the boundary. For example, compactify the ambient product, embed it into projective space and use a flag consisting of the projective closure and the closed complement of the original locally closed source in it. The ambient projective space is pure-dimensional, so the flag construction of \cite[Theorem 5.2]{HN} applies even for a reducible source. Restrict back over $S$. One may also enumerate algebraic stratifications since the frontier conditions, smoothness and limiting tangent and secant inclusions are testable by algebraic and real quantifier elimination, using quantified neighborhood conditions in Grassmannians and projective spaces.

Remove closures of the images of nondominant strata and of critical values on the dominant strata. Generic smoothness leaves a nonempty open. If the strata used a finite extension of $K$, intersect the finitely many conjugates of the good open. The map on the compactification is proper, and its restriction to each stratum is a submersion. In local ambient coordinates the map is the base projection, so Thom's first isotopy lemma \cite[Part I, \S1.5]{GM} gives a locally trivial pair. This gives local triviality on the complement. By \cite[\S6.1.2]{BBU} and \cite[Theorems 3.27, 4.3 and \S4]{Saito}, the cohomology carries its admissible variation. More explicitly, the direct image of the constant complex has locally constant cohomology on this open. For $d=\dim S$ this says ${}^p H^{j+d}(Rf_*\Q_X)|_{S^\circ}=(R^j f_*\Q_X)|_{S^\circ}[d]$. Restriction to a point recovers fiber cohomology because the base-change map is an isomorphism on underlying complexes by local triviality, and the realization functor is conservative. The remark before \cite[\S4.6, p.~328]{Saito} identifies this mixed Hodge structure with Deligne's on each fiber. Indeed a quasi-projective fiber is closed in the smooth complement of its projective boundary in projective space. Use the integral system modulo torsion as lattice.

Triangulate $S^\circ(\C)$ compatibly with $s$ and use a finite simplicial retract as detailed in \Cref{app:coho}. A spanning tree and the remaining edges yield finitely many piecewise semialgebraic loops generating the fundamental group. For a loop $\lambda$ pull the family back to $[0,1]$. Restriction to either endpoint from the total pullback induces an isomorphism on ordinary cohomology, since a locally trivial bundle over the interval is trivial. The second restriction composed with the inverse of the first is the transport in the common endpoint marking. This is the construction used for comparison markings in \cite[\S4]{KZ}. Compute integrally modulo torsion. Multiplication modulo four gives the finite quotient, and traversal of its Cayley graph gives representatives. For a representative $w$ and a generator $g$ or its inverse, take $wg\,\overline{wg}^{-1}$, where the bar denotes the representative of its residue. Telescoping along any word in the kernel proves that these matrices generate $\Gamma_4$.

\subsection{Comparison for a nonproper family}\label{sec:nonproper}

We record why one can use the same open in a geometric and an arithmetic calculation. For finite coefficients $\Lambda=\Z/\ell^a$, the comparison theorem \cite[Exp.~XVI, Theorem 4.1]{SGA4} identifies the analytification of the \'etale $R^jf_*\Lambda$ over $\C$ with the classical direct image. Its constructible-coefficient case permits nonproper $f$. Extension from a number field to $\C$ commutes with this direct image by smooth base change and passage to limits \cite[Exp.~XVI, Corollary 1.2 and Exp.~VII, Corollary 5.11]{SGA4}. Every finite subset of $\C$ lies in a smooth finitely generated $K$-subalgebra by localization and generic smoothness. The same applies to fibers.

On our open the classical direct image is locally constant with stalk the cohomology of the fiber. Functoriality of comparison shows that the algebraic base-change map to a geometric fiber over an algebraic point is an isomorphism. To see local constancy on the \'etale site, represent generators and the finitely many relations of the finite stalk at a geometric point over a closed point on an \'etale neighborhood. We get a map from the constant stalk there, an isomorphism at the chosen point. After finite field extension take the neighborhood geometrically connected. On its analytification the map between local systems is an isomorphism throughout. This detects the \'etale isomorphism at closed points, which suffices by constructibility \cite[Exp.~XVI, Theorem 5.1]{SGA4}. Such neighborhoods cover the closed points and hence the base. The same proof works over $\C$ itself. Thus we obtain finite local systems at every level on one open. Inverse limits modulo torsion give the usual lattice by finite type of the Betti complexes. Topological monodromy has dense image in the geometric \'etale image by Riemann existence \cite[Exp.~XI, Theorem 4.3]{SGA4}. Here connected finite \'etale covers over $\kk$ stay connected upon extension to $\C$, so the density also holds for the geometric image over $\kk$. Polynomial vanishing is preserved under this closure. Zariski closure of rational matrices commutes with field extension by linear algebra in each degree.

\subsection{Field degree with approximation}

We use the Hilbert specialization method of \cite[Lemma 6.1 and Remark 6.4]{MT2}. We include the finite quotient and approximation steps to explain why the search can omit the arithmetic image calculation.

\begin{lemma}\label{lem:bounded}
Under the assumptions of \Cref{thm:algorithm}, Hodge-generic points satisfying its degree bound meet every nonempty complex open set.
\end{lemma}

\begin{proof}
In dimension zero the base is a $K$-point. Otherwise put $K'=K$ at a nonreal embedding and $K'=K(i)$ at a real one. Shrink to a finite \'etale map $\pi:U\to B_0\subset\A^{\dim S}_{K'}$ of degree $D$ inside the good open. This preserves the generic group and connected monodromy, since inclusion of a dense open in a smooth connected complex variety surjects on fundamental groups by general position. Choose a small neighborhood inside the desired open set on $U$ on which $\pi$ is invertible onto an open ball.

Let $A$ be the compact image of $\pi_1^{\et}(U)$ on the free dyadic cohomology lattice of rank $n$. By comparison $N_{\Q_2}$ lies in the identity component of its Zariski closure. We need a finite quotient $A_0$ such that any closed subgroup surjecting onto it equals $A$.

Set $P_a=A\cap (1+2^a M_n(\Z_2))$ for $a\ge2$, and $P=P_2$. The group $P$ is pro-$2$. Identify $P_a/P_{a+1}$ with a subspace of $M_n(\mathbb F_2)$ by the leading coefficient. Squaring carries that coefficient unchanged into the next space. These subspaces increase and eventually stabilize. Choose lifts of bases through the start of the stable tail. Their successive squares supply all further leading coefficients, so successive approximation proves finite topological generation of $P$. The closed subgroup $\Phi$ generated by squares and commutators in $P$ is characteristic in $P$ and of finite index since $P/\Phi$ is elementary abelian and finitely generated. Take $A_0=A/\Phi$. If a closed $H\le A$ surjects onto $A_0$, then $H\cap P$ surjects onto $P/\Phi$. If $H\cap P$ were proper, some finite $2$-group quotient would have proper image, lying in a maximal subgroup of index two. Its corresponding character of $P$ kills $\Phi$, a contradiction. Hence $P\subseteq H$ and $H=A$.

The quotient defines a connected Galois cover $U'\to U$. The composite $U'\to B_0$ is finite \'etale with irreducible source over $K'$. Apply Hilbert irreducibility to a connected Galois closure over $B_0$, allowing a constant extension. By \cite[Proposition 3.3.1]{Serre} outside a thin subset of $B_0(K')$ the fiber of that closure is connected. We can take such a point in the prescribed ball. Indeed \cite[Theorem 3.5.3]{Serre} provides finitely many other places at which the simultaneous closure of the thin set misses a nonempty product open. Weak approximation imposes these conditions together with the ball at our complex place.

For this $b\in B_0(K')$, both $U'_b$ and $U_b$ are connected by surjectivity from the Galois closure. Choose the lift $s$ in the prescribed neighborhood. Then $[K'(s):K']=D$. Connectedness of the torsor over this closed point says that the Galois image of $K'(s)$ surjects onto $A_0$ and hence equals $A$ up to choice of paths. Comparing at the chosen lift, the dyadic inclusion of \Cref{sec:inputs} gives $N_{\Q_2}\subseteq (M_s)_{\Q_2}$. Thus $N\subseteq M_s$ by faithful scalar extension, and \Cref{lem:product} proves genericity. Finally $[K(s):K]\le [K':K]D$.
\end{proof}

\section{Leaf dimensions from translation monodromy}\label{sec:leaves}

This part uses the fixed-part facts in \Cref{sec:fixed} and mixed Ax--Schanuel. Neither the comparison of a single period point nor its effective version is needed. We work with the extension \eqref{eq:extension}. On a possibly singular reduced base, the data used locally are flat markings and holomorphic filtrations by subbundles giving the stated structures on each fiber. We require admissibility upon pullback to smooth algebraic bases, in particular smooth strata and resolutions. This is the interpretation of the admissible normal function in \cite[\S\S1.2, 3.1]{GZ}. For the geometric application we give a reduction by finite normalization below which also works with branchwise data.

\subsection{Real lifts and weak period domains}

In a flat marking let $a_x\in E_\R$ denote the unique lift of $1$ lying in $F_x^0 E_\C$. Existence and uniqueness use strictness and the real-linear isomorphism
\[
                     V_\R\xrightarrow{\ \sim\ } V_\C/F_x^0 V_\C
\]
given by weight $-1$. It follows that $a_x$ varies continuously, and real analytically on the smooth base. A flat integral lift of $1$ identifies its difference from $a_x$, up to a sign, with the Betti coordinate of $\nu(x)$ modulo the lattice. Thus the local intersection with the leaf through $\nu(x)$ is the germ at $x$ of
\begin{equation}\label{eq:real}
                             a_x\in F_y^0 E_\C,
\end{equation}
where $a_x$ is kept fixed in the marking. The possible lattice adjustment is locally constant at the chosen lift. Finite isogenies or multiplication of the normal function by a nonzero integer leave these germs unchanged.

Fix an irreducible $Y$ as in \eqref{eq:T}, and work first on a smooth dense open $Y^o$. Shrinking it and passing to a connected finite \'etale cover preserve the connected algebraic monodromy $N_Y$. In a marking the pure image is $N_{V,Y}$ and the kernel is the translation space $U_Y$, a rational vector group identified with a subspace of $V$ by evaluating differences on a lift of $1$.

\Needspace{5\baselineskip}
\begin{lemma}[Vertical dimension]\label{lem:vertical}
The subspace $U_Y$ is a Hodge substructure at a very general point. Its dimension is even. Write $d_Y$ for the complex dimension of the weak Mumford--Tate domain of the lifted mixed period image, and $d_{0,Y}$ for the dimension of its projection to the pure flags. Then
\begin{equation}\label{eq:vertical}
                             d_Y-d_{0,Y}=u(Y).
\end{equation}
The complex Zariski closure of the pure flag projection has dimension $d_{0,Y}$ when taken for that weak domain.
\end{lemma}

\begin{proof}
By \Cref{lem:product} on $Y^o$, $N_Y$ is normal in its generic Mumford--Tate group. The translation space is stable under conjugation, which acts through the action on $V$. Thus it is a Hodge substructure at a very general point. Its two complementary sets of Hodge types, those with first index nonnegative and those with second index nonnegative, have the same dimension.

By \cite[Theorem 7.2 and Remark 7.3]{GK} the weak domain is the orbit of the connected real monodromy group with its complex unipotent radical, i.e.\ $N_Y(\R)^+ U_Y(\C)$, through a lifted flag. Here and below $N_Y(\R)^+$ means the identity component of the real points of the algebraic group. The projection is the pure monodromy orbit. For clarity, at a very general flag the complex Lie algebras of the groups, inside endomorphisms, are mixed Hodge structures. The stabilizer of a filtration has Lie algebra $F^0$ since its infinitesimal endomorphisms preserve every filtration step. The pure real orbit is open in the complex flag orbit because types with negative first index in weight zero are paired with their conjugates. Hence the real Lie algebra maps onto the quotient by $F^0$ as a real vector space. In the mixed case the remaining vertical directions are supplied by $U_Y(\C)$. Indeed, strictness applied to
\[
              0\longrightarrow U_Y\longrightarrow\Lie N_Y
                   \longrightarrow\Lie N_{V,Y}\longrightarrow0
\]
gives an exact sequence after complexification and quotient by $F^0$. Thus both orbit dimensions equal their complex algebraic orbit dimensions, and the difference is $\dim_\C(U_{Y,\C}/F^0)=\dim_\Q U_Y/2$. This also gives the assertion about Zariski closure.
\end{proof}

The dimensions in \eqref{eq:vertical} agree with those of $Y^{\rm ws}$ and $[p](Y^{\rm ws})$ in \cite[Definition 4.3 and (6.1)]{GZ}, where the union in (6.1) runs over $Y$ in the original base and the weak closure uses a lift of the period image on a smooth dense open of $Y$. We do not assume a finite-fiber map is finite or pull back a stratum computed on the entire image. One can mark on a resolution of $Y$, which is proper and an isomorphism over a dense smooth open. The latter surjects on the fundamental group of the resolution. The lifted image on that open extends on the resolution and lies in the same weak domain by \cite[Theorem 7.2]{GK} applied to the resolution itself. Surjectivity of the resolution gives all the image branches, with possible changes of marking by the covering group. Changing the branch of the lift only translates the weak domain. Equivalently, for a chosen irreducible lift of the image, an open patch coming from the smooth dense source determines the same weak closure by analytic continuation and \cite[Remark 7.3]{GK}. Passing to a discrete arithmetic quotient does not change these dimensions. It follows that under the finite-fiber hypothesis the strict inequality in the definition of $\Deg(t)$ becomes $\dim Y+t>u(Y)$ with $\dim Y>0$, exactly the criterion for $T_{1,t}$.

\subsection{Two descriptions by local incidence}

We enlarge the leaf equation in two ways. To allow dimension loss $h$ in \eqref{eq:T}, we let the flat lift move in an affine space of dimension at most $h$. To pass from real geometry to algebraic equations, we also allow a complex initial lift.

\Needspace{5\baselineskip}
\begin{definition}\label{def:inc}
At $x$ choose $0\le l\le h$, a complex lift $a\in F_x^0 E_\C$ of $1$ and $v_1,\ldots,v_l\in V_\C$ independent modulo $F_x^0 V_\C$. Keep these vectors flat. Consider the analytic germ at $(x,0)$ in $S\times\C^l$ defined by
\begin{equation}\label{eq:inc}
                        a+\sum_{i=1}^l z_i v_i\ \in\ F_y^0 E_\C .
\end{equation}
Let $C_{r,h}$ be the set of $x$ for which some such germ has dimension at least $r$. Locally fix a positive definite Hermitian metric in flat coordinates. Let $R_{r,h}$ use only $a=a_x$ and orthonormal frames $v_i$ in $\overline{F_x^0 V_\C}$. The latter space is a complement to $F_x^0 V_\C$. The metric does not affect existence, since changing a basis just changes $z$ linearly.
\end{definition}

\begin{proposition}[Incidence criterion]\label{prop:inc}
For every $r\ge1$ and $h\ge0$,
\[
                      C_{r,h}=T_{r,h}=R_{r,h}.
\]
This common set is closed in the Euclidean topology.
\end{proposition}

For $h=0$, \eqref{eq:real} identifies $R_{r,0}$ with $\Bet(r)$. The two inclusions below and the closedness argument thus prove the set-theoretic formulas of \Cref{thm:leaves}. In \Cref{sec:descent} we use $C_{r,h}$ for computation. A general complex lift allowed here need not represent any real leaf through the original point.

\paragraph{From the incidence to a subvariety.}
Suppose $x\in C_{r,h}$. In local holomorphic coordinates for $E_\C/F^0$, the $v_i$ have a nonzero $l$-row minor. Solving those rows gives $z$ uniquely as a holomorphic function of $y$ on the incidence. Hence an irreducible solution germ of dimension at least $r$ projects isomorphically onto an analytic germ of that dimension. Let $Y$ be its Zariski closure in $S$. Take a small smooth patch of this germ in $Y^o$, still Zariski dense in $Y$ by the identity theorem on an irreducible representative. In particular $\dim Y\ge r$. This step works also when $x$ is singular.

Use the lifted period graph over $Y^o$, the fiber product with the classifying space over its arithmetic quotient. One may pass to a torsion-free finite level, choosing a lift of the patch. Its projection is still Zariski dense on the irreducible covering base by finiteness. In the flag space the equation obtained by eliminating $z$ is the closed rank condition that the images of $a,v_1,\ldots,v_l$ modulo $F^0$ have rank at most $l$. Take a global irreducible analytic component $Z$ of its intersection with the lifted graph containing the lifted patch, shrinking the patch if necessary. Such a component exists by local finiteness of the analytic decomposition. It has dimension at least $r$, projects densely in the Zariski topology to the base, and its independence open is nonempty. All markings here are kept in the fixed vector space of the classifying space.

By mixed Ax--Schanuel \cite[Theorem 1.1 and Remark 7.3]{GK}, with the Zariski closure taken in the product of the algebraic base and the compact dual,
\begin{equation}\label{eq:ax}
                    \dim \overline Z^{\Zar}\ge \dim Z + d_Y .
\end{equation}
To bound the other side, fix a pure flag and $z$, and put $a'=a+\sum z_i v_i$. The mixed flag is then uniquely given by
\[
       F^i E_\C =
         \begin{cases}
           F^i V_\C,& i>0,\\
           F^i V_\C+\C a',& i\le0.
         \end{cases}
\]
This is algebraic in the flag and $z$ over $\C$ even when the fixed parameters are transcendental. It applies on the dense independence open of $Z$, so it bounds the entire Zariski closure. By \Cref{lem:vertical} and \eqref{eq:ax},
\[
                r+d_Y\le\dim\overline Z^{\Zar}\le\dim Y+d_{0,Y}+l.
\]
Consequently $\dim Y+h-u(Y)\ge r$ and $x\in T_{r,h}$. Keeping $\dim Y$ in this estimate is what permits a period fiber of any local dimension at $x$.

\paragraph{From a subvariety to the incidence.}
Take a qualifying $Y$ in \eqref{eq:T}. Work over $Y^o$ at level four. The translation space gives a subvariation $U_Y\subseteq V$. To justify this, it is monodromy stable by normality and is Hodge at a very general point. The determinant line has trivial monodromy since its action preserves a lattice and the group is connected. For $u=u(Y)$ the determinant has type $(-u,-u)$, so its twisted generator $\omega\in(\bigwedge^{2u}V)(-u)$ is a flat Hodge vector at that point, hence everywhere by the fixed part. The kernel of the morphism $v\mapsto v\wedge\omega$ from $V$ to $(\bigwedge^{2u+1}V)(-u)$ is $U_Y$. The zero space requires no argument.

In $E'=E/U_Y$ the monodromy acts through the reductive group $N_{V,Y}$. The sequence with quotient $\Q(0)$ splits as a representation of this group, so the invariants of $E'$ map onto $\Q(0)$. By the fixed-part theorem those invariants are a constant subvariation. Its kernel over $\Q(0)$ is pure of weight $-1$. The unique real $F^0$-lift of $1$ in that constant variation is therefore flat. By uniqueness it is the image of the real lift in $E'$. This argument does not require a rational splitting as a Hodge structure.

At $x\in Y^o$ choose $a_x$ and $l=\min(h,u(Y))$ orthonormal vectors in
$U_{Y,\C}\cap\overline{F_x^0V_\C}$, a space of dimension $u(Y)$. Extend them flatly. The image of the left side of \eqref{eq:inc} in $E'/F^0$ is identically zero. Hence, by strictness, \eqref{eq:inc} is the vanishing of a section of $U_{Y,\C}/F^0$ in the varying filtration. The rank of that holomorphic bundle is $u(Y)$. At $(x,0)$ the section vanishes, and the dimension theorem for $u(Y)$ equations gives local dimension at least
\[
                     \dim Y+l-u(Y)\ \ge\ r .
\]
The inequality uses both defining conditions on $Y$. Finite level is a local isomorphism. This proves $Y^o\subseteq R_{r,h}$.

\paragraph{Limits of frames.}
For $x_j\to x$ in a marking chart with $x_j\in R_{r,h}$, pass to a subsequence with constant $l$. The lifts converge to $a_x$. Compactness of the Stiefel manifold of orthonormal frames gives a limiting frame in $\overline{F_x^0V_\C}$, still independent modulo $F_x^0$. Regard $a,v_i$ temporarily as free complex parameters in \eqref{eq:inc}. The incidence is analytic, and its local fiber dimension for projection to those parameters is upper semicontinuous on the incidence space. Applying this at the converging points with $z=0$ gives the required dimension at the limit. No properness of the complex parameter projection is used. Thus $R_{r,h}$ is Euclidean closed and contains every qualifying $Y$. Together with $R_{r,h}\subseteq C_{r,h}\subseteq T_{r,h}$ this proves \Cref{prop:inc}.

\paragraph{Branchwise interpretation.}
If the local holomorphic data are taken on the branches of a reduced base, one can apply the argument on its finite normalization $\pi:\widetilde S\to S$ component by component. For any finite surjective map with pulled-back data, $T_{r,h}(S)=\pi(T_{r,h}(\widetilde S))$. Indeed any irreducible subvariety upstairs is generically finite over its image, and for each irreducible $Y$ downstairs some component over it maps onto $Y$. On suitable smooth opens the maps are finite \'etale in characteristic zero, so dimensions and connected monodromy agree. The local dimension of the leaf intersection downstairs is the maximum of those over the finitely many points above it, since each branch lift is given by \eqref{eq:real}, and finite maps preserve the dimension of analytic germs. Thus the Betti formula and closedness descend. This finite reduction is distinct from measuring a germ on a resolution with positive-dimensional exceptional fibers.

\section{Equations and the field of definition}\label{sec:descent}

We first give a finite construction over the coefficient field of a filtered connection. For geometric extensions we then give a separate descent argument over the field of the cycles. These fields need not have been identified in the input.

\subsection{A finite computation on a smooth base}

For the computation take a finite affine atlas, algebraic bundle frames and transition maps, matrices of the connection, subbundles giving the filtrations, and matrices of the inclusion and projection in \eqref{eq:extension}. We assume the promised flatness, exactness and Hodge-theoretic hypotheses. All data for the effective assertion are over a number field with specified embedding. For the closedness assertion over $\C$, existence of algebraic data follows from the algebraic version of \cite[Theorem 3.27 and the following remark]{Saito}. Denote the corresponding bundles by $\cE,\cV$.

Fix $0\le l\le\min\{h,\rk(\cV/F^0)\}$. Over $S$ form the smooth algebraic space of parameters
\[
 P_l=\{(y,a,v_1,\ldots,v_l): a\in\cE_y,\ a\mapsto1,\
                 v_i\in\cV_y\text{ independent modulo }F_y^0\}.
\]
It is an open in an affine bundle. The connection gives a regular integrable horizontal distribution $\cD$ on it. Let $B\subset P_l$ require that the image of $a$ in $\cE_y/F^0$ belong to the span of the images of the $v_i$. The condition is closed on $P_l$, given by all $(l+1)\times(l+1)$ minors of the augmented matrix. If $l=\rk(\cV/F^0)$ there are no such minors and $B=P_l$. We have deliberately left the initial condition $a\in F_y^0\cE$ out of $B$. Along a horizontal leaf, $a,v_i$ are flat and the coefficients $z_i$ in \eqref{eq:inc} are determined holomorphically by a nonzero minor. At an initial point with $a\in F_y^0\cE$ they equal zero. The required dimension is therefore the local intersection dimension with $B$.

We give the rank calculation for completeness. For related constructions see \cite[Proposition 8 and Corollary 9]{BN}, \cite[Proposition 20]{BD}, and \cite[Proposition 3.10]{BU}. The number of strict reductions below counts iterations only. Computing radicals and projecting can be expensive.

\begin{lemma}\label{lem:tangent}
For a regular algebraic foliation $\cD$ on a smooth complex algebraic variety and a closed subvariety $B$, start with $B_0=B_{\red}$ and put
\[
 B_{i+1}=\{q\in B_i :\dim(T_qB_i\cap\cD_q)\ge r\}_{\red}.
\]
The stable set consists exactly of points where the local leaf intersects $B$ in dimension at least $r$. For nonempty $B$ there are at most $\dim B+1$ strict reductions.
\end{lemma}

\begin{proof}
The tangent condition is closed, given by the rank of the differentials of generators of the radical ideal restricted to $\cD$. Any irreducible leaf-intersection germ of dimension at least $r$ survives every step, by testing its smooth part and taking closures.

Conversely, suppose an irreducible component $W$ of $B_i$ lies in $B_{i+1}$. Work in a Frobenius chart where the leaves are fibers of a holomorphic submersion. On the smooth part of $W$ off other components the differential of this submersion restricted to $W$ has kernel dimension at least $r$. On the dense open of maximal rank in each such local branch, the constant rank theorem gives actual fiber dimension at least $r$. Local fiber dimension is upper semicontinuous, so every point of $W$ is a true solution. Here the same local assertion as in \Cref{prop:inc} suffices. One proof slices a fiber of local dimension $d$ through the point by $d$ general linear equations until it is isolated. In a small closed ball the sliced fiber misses the boundary. This persists for nearby parameter values and nearby parallel slices, whose fibers inside the ball are then compact analytic sets in an affine chart, hence finite. This bounds the nearby local dimensions by $d$.

Thus a retained component is permanent. Every other component produces only components of strictly smaller dimension. Tracing any remaining nonpermanent component backwards gives a strict dimension drop at every step. This proves the bound and the claim at stabilization.
\end{proof}

\begin{proof}[Completion of the proof of \Cref{thm:leaves}]
Compute the stable set of \Cref{lem:tangent}, intersect with the initial condition $a\in F_y^0\cE$, project to $S$, and take the union over $l$. Chevalley's theorem makes the result constructible. By \Cref{prop:inc} it is $T_{r,h}$ and is Euclidean closed, hence Zariski closed. It is therefore legitimate to compute the final image by taking its closure with elimination. Retain all open conditions until this step, for instance by inverting nonzero minors in separate charts. Derivatives along horizontal vector fields, radicals, and elimination are effective and preserve the field of the data in characteristic zero.

For a singular base take a finite stratification by smooth locally closed algebraic varieties. Every irreducible closed $Y\subseteq S$ has a dense open on some stratum, and its relative closure there has the same dimension and connected monodromy. Conversely the closure in $S$ of any qualifying subvariety of a stratum satisfies the same inequalities. Hence $T_{r,h}$ is exactly the finite union of the closures in $S$ of the loci computed on the strata. This proves algebraicity and effectivity with the indicated inputs. The Betti and degeneracy identifications were proved in \Cref{sec:leaves}.
\end{proof}

\subsection{The geometric extension on an arbitrary subvariety}\label{sec:geometric}

We use a family of cycles as in \cite[\S C.5, Theorem C.6]{GZold} and \cite[\S2]{GZht}, a formal sum of flat dominant integral subschemes with the indicated homologically trivial fibers. Coefficients can be cleared throughout. Write $p$ for codimension and $d$ for relative dimension. With $L$ cup product by the relative polarization, the pure system is the primitive part
\[
 V=\ker\bigl(L^{d+2-2p}:R^{2p-1}f_*\Q(p)
                 \longrightarrow R^{2d+3-2p}f_*\Q(d+2-p)\bigr).
\]
One may work first with all of $R^{2p-1}f_*\Q(p)$ and push out by the Lefschetz projector. The cycle primitivity assumption gives vanishing under the indicated power of $L$ on rational Abel--Jacobi classes. To check compatibility, on one fiber take a smooth complete intersection $i$ of $d+2-2p$ general members of a sufficiently high power of the polarization, meeting the support strata transversely. Restriction of the support sequence below takes the class to the restricted cycle class, and Gysin pushforward takes it to the class of the pushed-forward cycle, by functoriality of fundamental classes. Thus $i_*i^*$ on the extension corresponds to intersection on cycles and to cup product by the complete-intersection class on cohomology, by the projection formula. Divide out the power of the multiple used. The support description and invariance under rational equivalence are given in \cite[(4.5.18)--(4.5.20)]{Saito}. The primitive projection therefore retains the given class up to integral isogeny. More explicitly, the complement $L H^{2p-3}$ maps isomorphically onto the target by hard Lefschetz, with the evident zero-space convention. The kernel on Jacobians differs from its identity component by a finite group. The corresponding rational projections and changes of lattices preserve the local dimensions as in \eqref{eq:real}.

\paragraph{Regularity on branches.}
The extension attached to the cycle on smooth bases is the usual admissible extension \cite[\S\S2.1, 2.4 and Proposition 11.3]{Hain}. Base change of the flat families of subschemes, with their fiber multiplicities, gives the same cycles on the corresponding fibers. In particular on every smooth restriction or resolution we have these data. We explain the passage to a normal base, which suffices by finite normalization. The pure local system has local markings even on this base. In a relative projective embedding, project nearby smooth fibers onto the central fiber in a tubular neighborhood. The relative implicit function theorem in finitely many charts gives a local graph near each point of the central fiber, with projection onto the central fiber a local diffeomorphism. Compactness gives a common neighborhood, and properness excludes any additional sheets. Indeed, two preimages with the same projection over a sequence of parameters approaching the center would have a subsequence converging to the same point of the central fiber, contradicting local uniqueness. This gives a continuous local trivialization. The relative implicit function argument works over a singular parameter space by restricting the local defining equations with independent relative derivatives from an ambient parameter chart.

The flags in these coordinates and the section on a proper resolution are constant on fibers of the resolution, since they are those of the identical smooth fiber and cycle. Thus they descend continuously by the quotient topology. For holomorphic descent on the normal base we first descend the flag map in local target charts by $\pi_*\cO_{\widetilde S}=\cO_S$ for a resolution $\pi$, then descend the section in the resulting family of tori in the same way. A local holomorphic lift modulo the lattice gives the extension flag, and changes of lifts by integral flat sections define the local system of the extension. In particular the local calculation in \Cref{sec:leaves} applies on each normalization branch. No dimension of a resolution fiber has been added.

\paragraph{A comparison diagram.}
Let $Y$ be any irreducible closed complex subvariety of the base, with no field-of-definition condition. Restrict to a smooth dense open $Y^o$. After a further shrinking and a finite \'etale cover if needed, label the components of the supports on the geometric generic fiber, and let $D$ be their reduced union in the restricted family. This is possible by taking a finite splitting field for the components, spreading out and removing the branch locus. Multiplicities are those of the pulled-back cycles, including when a generic support splits or components coincide on $Y$. Marking $D$ and the component intersections in a proper stratification gives a further open with locally trivial pairs. It suffices throughout to work there, since connected monodromy is unchanged.

On a fiber $X_y$ the cohomology with supports in $D_y$ vanishes in degrees below $2p$, and $H^{2p}_{D_y}(X_y,\Q(p))$ is freely generated by the codimension-$p$ component classes. Indeed remove the singular and intersection loci and all components of larger codimension. These removed sets have codimension at least $p+1$, so their supports vanish through degree $2p+1$ by stratifying into smooth pieces and using the Thom isomorphism and the supports sequence. The remaining disjoint smooth supports give the assertion. The same argument with purity works for \'etale cohomology, or one can compare the support exact sequences over $\C$.

Suppressing the Tate twist $(p)$ throughout the sequence, the relevant part of localization is
\[
 0\to H^{2p-1}(X_y)\to H^{2p-1}(X_y\setminus D_y)
 \xrightarrow{\partial} H^{2p}_{D_y}(X_y)\longrightarrow H^{2p}(X_y).
\]
Pull the middle term back along $1\mapsto [Z_y]$ from $\Q(0)$ into $\im\partial$ with the twists restored. This means taking pairs $(w,t)$ with $\partial w=t[Z_y]$. Homological triviality puts $[Z_y]$ in the image. These are maps of local systems on the chosen open. Under Poincar\'e duality this is the homology sequence of $(X_y,D_y)$ pulled back by the cycle. A lift of $1$ is represented by a chain bounding it, and comparison with an $F^0$ lift gives the Abel--Jacobi extension, up to the sign convention for the boundary. See \cite[\S2.1]{Hain} and the support calculation in \cite[\S8]{Mixed}. A sign change is immaterial for the kernel of monodromy. Finally push out to $V$. Even if the support class is zero, the pullback construction gives the correct split extension.

\begin{proof}[Proof of \Cref{thm:descent}]
Fix $\ell$ and $\sigma\in\Aut(\C/K)$. Apply the preceding construction over $Y^o$ and carry all its algebraic choices to the conjugate open over $Y^\sigma$. The comparison of \Cref{sec:nonproper} is compatible with localization, fundamental classes and cup product. For the component classes this follows already from the local fundamental class of a smooth divisor with the Tate twist and the transverse product description on a smooth support. The Lefschetz projector uses cup product and the inverse of an isomorphism, so commutes with comparison. Thus the diagram of \'etale sheaves constructed over $\C$ computes the Betti representation tensored with $\Q_\ell$, including its specified pure subobject.

Conjugation by $\sigma$ gives an equivalence of the geometric \'etale sites carrying one diagram to the other, since the family, polarization and cycles are over $K$. It thus identifies their monodromy representations up to compatible choices of base points. Topological monodromy is dense in the geometric \'etale image, and taking Zariski closure, the identity component and the kernel on the pure subspace commutes with scalar extension here. Consequently
\[
                           u(Y^\sigma)=u(Y).
\]
This argument applies to \emph{all} complex $Y$ occurring in \eqref{eq:T}. It uses no transport of a real leaf by $\sigma$ and no arithmetic Galois image theorem.

It follows that $\sigma$ preserves each $T_{r,h}$. In a projective embedding over $K$, take the reduced projective closure of this closed locus. In each degree the unique reduced row echelon basis of its homogeneous ideal in a fixed monomial order is fixed by all such $\sigma$. Its entries lie in $K$, the fixed field of $\Aut(\C/K)$ in characteristic zero. Intersecting back with $S$ proves descent. The identifications of \Cref{thm:leaves} complete the proof.
\end{proof}

\section{Dimension jumps, extrema, and two arithmetic examples}\label{sec:boundaries}

We specify the relation to the formulas and questions of Gao and Zhang. All equation and question numbers in this section referring to \cite{GZ} use version 2.

\subsection{Why a computation on the period image can overcount}

Write $\varphi$ for the mixed period map and $S'$ for its image. In the notation of \cite[(4.2)--(4.3)]{GZ}, let $S_{\ge r}$ denote the locus where the local period fiber has dimension at least $r$. The proposed replacement of $\Bet(t)$ by
\begin{equation}\label{eq:bad}
     S_{\ge t}\ \cup\
       \bigcup_{0\le r<t}\bigl(S_{\ge r}\cap
             \varphi^{-1}((S')^{\mathrm{Betti}}(t-r))\bigr)
\end{equation}
can enlarge the locus. The problem is already present in the second equality of \cite[(3.4)]{GZ}. See \Cref{fig:blow} for the local geometry. A different use of exceptional fibers, for typical Hodge loci, occurs in \cite[Theorem 7.1]{Mixed}.

\begin{example}[A blowup]\label{ex:blow}
Let $T$ be a fine modular curve with universal elliptic curve $\mathcal A/T$ and $D$ a fixed elliptic curve. Over $D\times T$ use the abelian surfaces $D\times\mathcal A_t$ and the section $(p,0)$ at $(p,t)$. This can also be realized on the dual by divisors $([p]-[0])\times\mathcal A_t$. The pure period varies locally injectively with $t$ by the upper half-plane uniformization. In the constant elliptic factor the extension records $p$ in a local covering coordinate. Hence the mixed period map is locally an immersion, and fixing the Betti coordinate in its image just fixes $p$. Work at an ordinary image point with these local coordinates, using a sufficiently high level to avoid finite stabilizers.

Blow up the base at this point and pull everything back. The period image is unchanged. In lifted coordinates, fixing a lift of $p$ still leaves the full upper half-plane from $T$ in the image. Indeed the lifted image before blowing up is the product of the elliptic covering coordinate with the upper half-plane, and blowing up the discrete set of lifts of the center maps surjectively back to that product. Along the exceptional curve the local period fiber has dimension one and the leaf in the image also has dimension one. Thus \eqref{eq:bad} contains the exceptional curve for $t=2$. On the blown-up surface the actual leaf equation fixes the coordinate on $D$. Its zero locus is a divisor through the point, of dimension one everywhere. For example, with local coordinates $x,y$ centered at the point and $x$ the coordinate on $D$, one chart has $(x,y)=(uv,v)$. The leaf equation there is $uv=0$. Hence $\Bet(2)=\varnothing$.
\end{example}

\begin{figure}[!hb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
\begin{scope}[shift={(-3.15,0)}]
\fill[DarkBlue!4] (-1.85,-1.12) rectangle (1.85,1.12);
\draw[black!30] (-1.85,-1.12) rectangle (1.85,1.12);
\draw[DarkBlue,line width=1.45pt] (0,-1.12)--(0,1.12);
\draw[DarkRed,line width=1.45pt] (-1.85,0)--(1.85,0);
\node[above right,DarkBlue] at (0,.53) {$u=0$};
\node[below,DarkRed] at (-.96,-.07) {$v=0$};
\fill (0,0) circle (1.7pt);
\node at (0,-1.49) {Blowup chart};
\end{scope}
\draw[->,thick] (-1.03,0)--(1.03,0) node[midway,above=3pt] {$(uv,v)$};
\begin{scope}[shift={(3.15,0)}]
\fill[DarkBlue!4] (-1.85,-1.12) rectangle (1.85,1.12);
\draw[black!30] (-1.85,-1.12) rectangle (1.85,1.12);
\draw[DarkBlue,line width=1.45pt] (0,-1.12)--(0,1.12);
\node[above right,DarkBlue] at (0,.53) {$x=0$};
\fill[DarkRed] (0,0) circle (2.4pt);
\node[below right,DarkRed] at (0,0) {center};
\node at (0,-1.49) {Period image};
\end{scope}
\end{tikzpicture}
\caption{A local model for \Cref{ex:blow}. The inverse image of the blue leaf contains its strict transform and the red exceptional curve. Their union has complex dimension one even at the crossing.}\label{fig:blow}
\end{figure}

\subsection{Two extremal formulas}

Let $S$ be smooth irreducible of dimension $m>0$. Write $G=\MT(E)$ generically, $W=\radU G$, and for a connected rational normal subgroup $N\triangleleft G$ put
\[
       d_N=\dim\varphi_{/N}(S),\qquad w_N=\tfrac12\dim(N\cap W).
\]
Here $\varphi_{/N}$ is the quotient period map of \cite[(2.11)]{GZ}, and image dimension is generic analytic rank. The kernel of $G\to\GL(V)$ is $W$, since it is a translation subgroup and the pure image is reductive. The intersection in $w_N$ is a Hodge substructure of $V$ at a very general point, so $w_N$ is integral. Finite changes of level do not change ranks or the tests for full coverage by $T_{r,h}$. For the latter assertion, a finite \'etale pullback of any qualifying $Y$ is covered by components mapping finitely onto $Y$, with the same connected monodromy. Conversely a qualifying component upstairs maps to a qualifying variety downstairs.

\begin{proposition}\label{prop:full}
For $r\ge1$ the equality $S=T_{r,h}$ holds if and only if there exists such an $N$ with
\begin{equation}\label{eq:full}
                   m-d_N\ge r,\qquad m-d_N+h-w_N\ge r.
\end{equation}
\end{proposition}

\begin{proof}
The quotient construction \cite[Proposition 5.1 and \S7.2]{GK} gives a period map with fibers downstairs algebraic by \cite[Corollary 6.7]{BBKT}, since they pull back points in a quotient mixed Hodge variety. One can pass to level for this assertion. On an irreducible subvariety with constant quotient period the connected monodromy maps trivially to $G/N$. Indeed take a faithful rational representation of $G/N$, realized on pullback to $G$ as a subquotient of a tensor construction on $E$ and its dual. At finite level the monodromy lies in $G$ and preserves the induced lattice and the graded polarizations on this subquotient. To see the latter, realize the pure graded subquotients by taking orthogonal complements of the kernels inside the graded subobjects, where the polarization is nondegenerate on every Hodge substructure. The lifted quotient period is constant by discreteness of each arithmetic orbit. Thus the monodromy preserves a fixed flag as well. By functoriality of the Deligne splitting it preserves the positive definite direct sum of the Hodge metrics of the graded pieces, transported to the split space. The common stabilizer of this metric and the lattice is finite. This uses compactness only for the polarization-preserving stabilizer. Conversely, if the connected monodromy of a subvariety lies in $N$, its weak orbit maps to a point by the orbit description of \Cref{lem:vertical}.

Take $S=T_{r,h}$ and choose a Hodge-generic $x$ at which every quotient map has maximal rank in local lifts. This is possible by countability of rational algebraic subgroups and the Baire property, working in a marked patch. Choose a qualifying $Y$ through $x$. Its generic group is $G$, since the group at $x$ is already $G$ (lift to a resolution if necessary). Thus $N=N_Y$ is normal in $G$ by \Cref{lem:product}. The quotient is constant on $Y$ and $w_N=u(Y)$. Consequently $\dim Y\le m-d_N$ by the local rank condition at $x$, giving \eqref{eq:full}.

Conversely, at a general point of maximal rank take the algebraic component of its quotient fiber through the local fiber germ. It has dimension $m-d_N$, and its connected monodromy lies in $N$. Its $u$ is at most $w_N$. Thus \eqref{eq:full} puts that point in $T_{r,h}$. Closedness gives the assertion.
\end{proof}

Let $r(\nu)$ denote the maximum complex rank of the projection of $d\nu$ to the vertical tangent along the Betti foliation as in \cite[(1.5)--(1.6)]{GZ}. The derivative of the local real Betti map followed by $V_\R\simeq V_\C/F^0_x$ is exactly this projection, as one sees by subtracting the flat leaf section through the point before differentiating. Since this section is holomorphic, the real rank of the Betti map is twice the complex rank of the projection. On the nonempty open of maximal rank the real constant rank theorem therefore gives local leaf dimension $m-r(\nu)$ over $\C$. The open is Zariski dense. Closedness of the strata gives
\begin{equation}\label{eq:rank}
 r(\nu)=m-\max\{t\ge0:\Bet(t)=S\}=\min_N(d_N+w_N).
\end{equation}
For the second equality apply \Cref{prop:full} with $h=0$, allowing the value zero for the maximum since the trivial subgroup has $d_N\le m$ and $w_N=0$. This recovers \cite[Theorem 4.1]{GZ}. The first equality uses a maximum where the last sentence of \cite[Theorem 4.2]{GZ} prints a minimum, which would always be zero.

Under the finite-fiber hypothesis define $t_0$ as in \cite[Definition 6.3]{GZ}, the least \emph{nonnegative integer} $t$ for which $\Deg(t)=S$. Taking $r=1$ in \Cref{prop:full} yields
\begin{equation}\label{eq:t0}
          t_0=\max\{0,\ \min_{N:\,d_N<m}(d_N+w_N-m+1)\}.
\end{equation}
The whole group is eligible. Allowing disconnected normal subgroups makes no difference, since taking the identity component preserves the Lie dimensions and local quotient ranks. The truncation in \eqref{eq:t0} is needed in \cite[(6.5)]{GZ}. For instance take a connected fine Siegel modular threefold of principally polarized abelian surfaces with full level, the first homology of the universal family and the zero normal function. The period map has finite fibers by the moduli description. The extension splits, $W=0$, and $u(S)=0$, so $t_0=0$. Taking $N=G$ gives $-2$ inside the minimum.

\subsection{Torsion and the field of the cycle}

\paragraph{The quantifier in Question 7.2.}
The universal assertion in \cite[Question 7.2]{GZ} fails for algebraic points. Take an elliptic curve $D$ over a number field, $S=D$, the constant family $D\times S\to S$, and $Z_s=[s]-[0]$. Here $d=p=1$ and primitivity is automatic in codimension two on a curve. The normal function is the identity under $D\simeq\operatorname{Pic}^0(D)$, while the Betti leaves are constant sections. Thus $\Bet(1)=T_{1,0}=\varnothing$. In contrast $T_{1,1}=S$ because $u(S)\le1$ and the curve itself qualifies. In the calculation of \Cref{sec:descent} the case $l=1$ fills the one-dimensional quotient, so the incidence imposes no equation along the leaf. Every torsion $s$ gives a torsion class in $\CH^1(D)$, including the zero class at $0$. This leaves intact the statement concerning transcendental parameters immediately after that question.

\paragraph{The family alone does not determine a field.}
The wording of \cite[Conjecture 1.11]{GZold} and \cite[Conjecture 9.2]{GZht} mentions the field of $f$. If the cycles may vary over larger fields, that wording needs a qualification. Consider the Fermat quintic curve
\[
 C:\quad x^5+y^5+z^5=0
\]
over $\Q$, the base $S=C\times C$, and the constant family $C\times S\to S$. For a primitive fifth root $\zeta$ take
\[
 \iota[x:y:z]=[\zeta y:\zeta^{-1}x:z],\qquad
 Z_{a,b}=[a]+[\iota a]-[b]-[\iota b].
\]
The automorphism $\iota$ is an involution. Its fixed locus consists of the five points on $x=\zeta y$ and $[-\zeta:1:0]$. Since $g(C)=6$, Riemann--Hurwitz gives genus two for the quotient $q:C\to D$. The normal function is $q^*([q(a)]-[q(b)])$, including at ramification points. The kernel of $q^*$ on the Jacobian is finite since $q_*q^*=[2]$.

Embed $D$ in its Jacobian by an Abel map. A nonzero translate meets this curve in only finitely many points. Otherwise the two irreducible curves coincide and translation restricts to an automorphism of the genus-two curve. This automorphism has finite order, and all its nonidentity powers act without fixed points. The resulting nontrivial unramified cyclic quotient is impossible since its degree would divide $g(D)-1=1$. Hence the difference map on $D\times D$ has finite fibers away from zero, with the diagonal as the zero fiber. The finite pullback kernel can add only isolated points to such fibers. The positive-dimensional germs for the constant-family Betti map are therefore exactly those on
\[
                        \Bet(1)=\Delta_C\cup\Gamma_\iota .
\]
Sending $\zeta$ to $\zeta^2$ changes the graph and preserves the diagonal. The union does not descend to $\Q$. This example explains the role of the common field in \Cref{thm:descent}, as explicitly required in \cite[\S7]{GZ}.

\section{Concluding remarks}\label{sec:conclusion}

The point test and the leaf test each replace a transcendental condition by a finite calculation. Their input requirements differ. In the first, the search for a Hodge-generic point starts with equations for a family. In the second, the computation starts with a filtered connection and extension maps, whereas descent only requires the geometric data. An efficient passage from cycle equations to usable equations for all the strata would require degree and cost control for these intermediate calculations.

Two quantitative questions remain. How short can a residue-field witness be for specified Hodge numbers? One possible source of improvement is to restrict the central characters that can occur in geometric families. Another is to find shorter equations than those obtained from invariants. And can one bound the height needed to produce a certified point in terms of the family, the projection and a radius in a specified chart? The field degree bound alone supplies no such estimate.

\section*{Research and verification statement}

AI systems, including OpenAI Codex, were used extensively in developing the arguments, checking sources, drafting this manuscript and reviewing its proofs in separate contexts. The arithmetic inputs in \Cref{sec:inputs} are cited results from recent preprints. The checks concerned their statements, applications and relevant proof steps. They did not independently reconstruct the underlying comparison theory. The algorithms are mathematical termination proofs. No general implementation, independent human peer review or end-to-end formal verification is claimed.

\bibliographystyle{alpha}
\bibliography{refs}
\clearpage
\appendix
\section{Tensor lengths and alternative period equations}\label{app:alternative}

\subsection{A determinant estimate in the recognition argument}

The reduction to the fourth tensor power and to short relations of determinant characters in the following proof is Pineda Montoya's \cite[Theorem 6.2]{PM}. We include the Hodge case for one letter to specify exactly where the estimate changes.

\begin{lemma}\label{lem:hadamard}
Let $V$ be polarizable, effective of weight $j>0$ and dimension $n>0$, and put $H=\Hg(V)$. Over $\C$, the pointwise stabilizer of all $H$-invariants in words in $V,V^\vee$ of even signed weight and length at most $L(n,j)$ has identity component $H_\C$. Here signed weight is $j$ times the number of primal slots minus $j$ times the number of dual slots.
\end{lemma}

\begin{proof}
Work over $\C$, and write $\mathfrak h=\Lie H_\C$. Let $X$ belong to the Lie algebra of the stated stabilizer. Set $E=\End V_\C$. Since $H$ is reductive, take an $H$-equivariant projection $P:E\to\mathfrak h$. The invariants of lengths two and four imply that $X$ commutes with $E^H$ and
\[
                    [X,P(Z)]=P([X,Z])\qquad (Z\in E).
\]
Thus $X$ normalizes $\mathfrak h$. For $Y=X-P(X)$ we have $[Y,\mathfrak h]\subseteq\mathfrak h\cap\ker P=0$. By connectedness $Y\in E^H$, and it commutes with $E^H$. Consequently on every isotypic summand it acts by a scalar $y_W$, indexed by the irreducible type $W$. Dual types have opposite scalars by the invariant coevaluation tensor in $W\otimes W^\vee$ inside $V_\C^{\otimes2}$, so self-dual types have scalar zero.

Retain one copy $W_i$ from each non-self-dual pair, $1\le i\le q$. Put $e_i=\dim W_i$ and $\delta_i=\det W_i$. If $q=0$ we are done. Otherwise $\sum e_i\le b$ by duality. Evaluate the characters $\delta_i$ on all field conjugates of the complexified Hodge circle, recording their integer exponents in rows of a matrix $A$. These conjugates generate a Zariski dense subgroup by the rational definition of $H$. Thus $\prod_i\delta_i^{c_i}=1$ exactly when $Ac=0$. Each entry in column $i$ has absolute value at most $je_i$, since the exponents on $V$ are differences of Hodge indices and the same multiset occurs after conjugation. Keep a basis of $r$ rows.

If $r<q$, choose $r$ pivot columns and adjoin one further column. On the resulting $k=r+1$ columns $I$, the signed maximal minors form a relation $c$ supported on $I$. These relations span the rational kernel as the extra column varies, also for $r=0$ with empty minor $1$. The length of the associated determinant tensor is $\sum_{i\in I} e_i |c_i|$. Append the row $(e_i\operatorname{sgn}(c_i))_{i\in I}$, with signs chosen by the last-row cofactor convention. The new determinant has precisely this absolute value. Divide column $i$ by $e_i$ and each of the first $r$ rows by $j$. Every entry now has absolute value at most one. Hadamard's inequality and the arithmetic--geometric mean inequality give
\[
 \sum_{i\in I} e_i |c_i|
 \le j^{k-1}k^{k/2}\prod_{i\in I}e_i
 \le j^{k-1}(b/\sqrt{k})^k
 \le j^{b-1}b^{b/2}.
\]
For $b\ge3$, the derivative of $x\log b-\tfrac12x\log x$ is positive on $[1,b]$. For $b=2$ the two possible integer arguments give equal values, and $b=1$ is immediate.

Realize a positive determinant by its alternating line, and a negative power using the dual and an equivariant splitting. The tensor is $H$-fixed, so its signed weight is even by evaluation at $-1$ on the Hodge circle. Its length is integral, hence within the bound. Since $Y$ annihilates it, $\sum_i c_i e_i y_{W_i}=0$. The vector $(e_i y_{W_i})_i$ therefore lies in the Lie algebra of the image torus of $(\delta_i)_i$, whose character relations are the integral kernel of $A$. This is also true for $r=q$ with no relations. Lift this vector to a central element of $\mathfrak h$, possible because characters kill the derived group. Its scalar on $W_i$ is its trace divided by $e_i$, and it satisfies the same duality relations. It equals $Y$ on all of $V_\C$. Thus $X\in\mathfrak h$. The opposite inclusion holds by definition, proving the claim.
\end{proof}

\subsection{A projection onto equations}

We give a second proof independent of short word recognition. It also controls the field needed to cut out the \emph{entire} point coset. Suppose $j,n>0$, $s\in S(\kk)$ and write $H=M_s$. Set
\[
       D_0=(jn^2)^{n^2},\qquad
       W=\Q[X_{ab}]_{\le D_0},\qquad m=\dim W=\binom{n^2+D_0}{n^2}.
\]
The following construction is a pure specialization of \cite[Lemma 6.1]{EZ}. The Hodge cocharacter and its conjugates generate $H_\C$. Starting at the identity, multiply by one such torus at a time, taking irreducible closure. Until $H$ is reached some choice increases dimension, since otherwise the current closure is stable under right multiplication by all generators. This gives a dominant product of at most $n^2$ one-parameter images. Choose exponents $0,\ldots,j$ in the Hodge cocharacter convention. The product entries are polynomials of degree at most $jn^2$. Its affine graph is defined by $n^2$ such equations. B\'ezout and linear projection bound the degree of the matrix closure by $D_0$.

A matrix outside that closure can be separated by a polynomial of degree at most $D_0$. Indeed, project the projective closure of dimension $d$ to $\PP^{d+1}$ from a general center so that the fiber through the given point misses the variety. A general linear space of codimension $d+1$ through the point misses it by the incidence dimension bound, and the center may be taken as a hyperplane of that space avoiding the point. Projection is finite on the variety since its center is disjoint, and the image hypersurface has degree at most the original degree. Pull back its equation, using the original equation in codimension one. In codimension zero there is nothing to separate. The space $W_0\subset W$ vanishing on $H$ therefore cuts out $H$ in $\GL_n$ by base change of the space of equations.

Right translation $\rho$ makes $H$ exactly the stabilizer of $W_0$, as is seen by evaluating translated equations at the identity for the reverse inclusion. For any algebraic subgroup the same construction, with a sufficiently large degree, realizes it as the stabilizer of the line $\det W_0$ in an exterior power. Here $H$ is reductive, so we can choose a rational $H$-equivariant projector $P:W\to W_0$. Its stabilizer under conjugation is precisely $H$. Scalars belong to $H$, so $P$ respects the grading $W=\bigoplus W_d$. Each $W_d$ is the $d$th symmetric power of a sum of $n$ standard representations. In $A=\bigoplus_d\End(W_d)$ the projector is a rational Hodge tensor of weight zero at $s$.

Use the equations
\[
                 \rho(X)P\rho(X)^{-1}\in F^0 A_{\dR,s}.
\]
After multiplication by $\det(X)^{D_0}$ their degrees are at most $nD_0$, since the $d$th block uses degree $d$ on $X$ and degree $(n-1)d$ on its adjugate. If they held on a whole component, the rational orbit span argument of \eqref{eq:flag} in weight zero would force $M$ to fix $\gamma\cdot P$. Since $\gamma$ normalizes $M$, this implies $M=H$. The same finite avoidance argument thus gives the alternative bound $nD_0$.

\subsection{Defining the point coset over a bounded extension}

Put $F=K(s)$ and $P'=\rho(c_s)P\rho(c_s)^{-1}$. Its coordinates are algebraic by \eqref{eq:point}. We have
\begin{equation}\label{eq:projector}
          X\in c_sH(\C)\quad\Longleftrightarrow\quad
                     \rho(X)P=P'\rho(X)\qquad(X\in\GL_n(\C)).
\end{equation}
These equations have degree at most $D_0$. By absolute Hodge transport \cite[Theorem 1.2]{AH}, Galois over $F$ preserves the rational space of de Rham images of all rational Hodge tensors in $A$. Indeed $A$ splits off sums of weight-zero tensor constructions on the smooth projective fiber by rational symmetrizers. All images have algebraic coordinates by \eqref{eq:point}. A basis is defined over a common finite extension, so the action factors through a finite rational matrix group in dimension at most $m^2$.

Such a group preserves a full lattice by summing the translates of any one lattice. Reduction modulo three on it is injective. If a nonidentity matrix is $I+3^a B$ with $a\ge1$ and $B$ nonzero modulo three, taking a power prime to three preserves $a$ and cubing increases it by exactly one. No such element has finite order. Thus the equations \eqref{eq:projector} are available over a field $F'/F$ with
\[
                     [F':F]\le |\GL_{m^2}(\mathbb F_3)|.
\]
For $H\subsetneq M$ every conjugate system still cuts out a set of dimension $\dim H$ in $\GL_n$. Choose a rational linear form nonzero on each component, again by finite avoidance. Multiply each degree-$d$ block by its $(D_0-d)$th power. On each component at least one equation of each conjugate system still has nonzero restriction, by irreducibility. Choose a rational combination of the homogenized entries whose conjugates are nonzero on each component of $B_s$, avoiding finitely many proper rational subspaces simultaneously. Taking the product over embeddings of $F'$ over $F$ gives another residue-field witness, of degree at most $D_0[F':F]$. Irreducibility of each component prevents this product from vanishing identically there.

\paragraph{Mixed flag variant.}
Suppose a mixed system is given with the same coset description, a flat rational weight filtration, and de Rham flags over $F$ at the point. Without reductivity one can still use the line $\det W_0$, taking $D_0$ here to be the computable general bound of \cite[Lemma 6.1]{EZ} for the rank and index range. Let $w$ span that line rationally, $e=\dim W_0$, and let its point type be $(p,p)$. Impose $(\bigwedge^e\rho(X))w\in F^p$. The degree is at most $eD_0$. If a whole component passed, the rational orbit span would be in $F^p$ everywhere by \cite[Lemma 6.2]{EZ}, and in $W_{2p}$ by flatness and preservation by $M,\Gamma$. After twisting by $p$ these would be Hodge vectors. The generic group would preserve the translated line, contrary to its strictly smaller stabilizer in the exceptional case. This variant presupposes the indicated comparison data. It is unnecessary for the decision algorithm.

\section{Computing a fiber group in Betti coordinates}\label{app:coho}

We prove \Cref{prop:compute}. An abstract presentation as a subquotient does not specify how the monodromy matrices in \Cref{sec:points} act in that presentation. We keep rational matrices for all the maps. The reduction follows \cite[Proposition 3.1]{KZ} and \cite[Lemma 4.1]{LL}. Using closed forms in arbitrary degree on smooth affine varieties avoids a final cut by hyperplanes.

\subsection{Finite topological calculations}\label{sec:top}

We use compatible semialgebraic triangulations over the real algebraic numbers as in \cite[\S\S4, 6.3]{KZ}. Here are details of effectivity relevant to noncompact spaces. Realize complex quasi-projective spaces as locally closed real semialgebraic sets, using, for example, rank-one Hermitian projectors of trace one as coordinates on projective space. Compactify boundedly and triangulate closures with the boundary and any finite list of closed subpairs marked. Such triangulations can be found by enumerating finite complexes and semialgebraic graphs, testing the homeomorphism and compatibility conditions by real closed field decision. Existence follows from semialgebraic triangulation and transfer to real algebraic coefficients. The same procedure applies to the pullbacks over compact intervals in \Cref{sec:good}.

After barycentric subdivision, the boundary subcomplex is full. On its complement renormalize the barycentric coordinates at nonboundary vertices to sum to one and put zero at the other vertices. Straight interpolation gives a deformation retraction onto a finite subcomplex, respecting the marked closed subsets (use their closures in the compactification). This computes ordinary cohomology of pairs. For a map of pairs compose inclusion of the source retract, the map, and target retraction. On the compact complexes enumerate subdivisions and simplicial approximations, testing the open-star inclusions by quantifier elimination. The simplicial approximation theorem applies also to the marked subcomplex by choosing at its points stars of target vertices in the target subcomplex, open in the whole target, and using compactness. The straight simplicial homotopy respects the pair. Different triangulations can be compared in precisely this fashion using the identity map. Integral chain calculations with Smith normal form, then rational linear algebra, give bases, pullbacks, and changes of bases. Products can be computed by the usual simplicial cross product, triangulating products of simplices compatibly.

\subsection{The marked subquotient}

Replace $Y$ by its reduction. If it is empty or the computed Betti number is zero, return the trivial group. First write $Y$ as an open of its projective closure $\bar Y\subset\PP^N$. Pull back the incidence complement
\[
          \{(x,H)\in\PP^N\times(\PP^N)^\vee:x\notin H\}
                     \longrightarrow\PP^N
\]
to $\bar Y$. The total space is affine by the Segre embedding and the map is a Zariski locally trivial affine-space bundle. If $g_1,\ldots,g_a$ cut out the inverse image of the boundary there, the affine variety given by $\sum_i b_i g_i=1$ with new coordinates $b_i$ is an affine-space bundle over the preimage of $Y$. For empty boundary take $g_1=1$. Write $A$ for the result. Both pullbacks induce isomorphisms on cohomology by local triviality and contractible fibers, hence isomorphisms of mixed Hodge structures by functoriality. The construction works over the input field.

Use a very good filtration \cite[Lemma D.2 and Corollary D.11]{HM}
\[
       \varnothing=A_{-1}\subseteq A_0\subseteq\cdots\subseteq A_m=A,
                  \qquad m=\dim A .
\]
Enumerate chains of closed subvarieties over $\kk$ and check $\dim A_i\le i$, smoothness of $A_i\setminus A_{i-1}$, and the vanishing of rational $H^q(A_i,A_{i-1})$ for $q\ne i$. The cited existence theorem suffices for this search. The exact sequences imply $H^q(A_i)=0$ for $q>i$. Discard empty and zero cohomology cases. If $j\le m$, write
\[
 C=H^j(A_j,A_{j-1}),\qquad
 p:C\longrightarrow H^j(A_j),\qquad i:H^j(A)\longrightarrow H^j(A_j).
\]
The map $p$ is onto by vanishing on $A_{j-1}$. Every restriction in $i$ is injective because $H^j(A_t,A_{t-1})=0$ for $t>j$. It follows that
\begin{equation}\label{eq:subquot}
          H^j(Y)\simeq p^{-1}(\im i)/\ker p .
\end{equation}
These are maps of mixed Hodge structures by the relative exact sequence \cite[Proposition 8.3.9]{DelIII}. In particular no splitting of a mixed Hodge structure is required.

Resolve the closure of the smooth open difference, keeping it unchanged there and making the reduced inverse image of $A_{j-1}$ a simple normal crossings divisor. The resulting projective map to $A_j$ induces an isomorphism on relative cohomology by proper excision. Indeed extension by zero from the common open computes the relative complex, and proper pushforward has zero stalk on the boundary for this extension by proper base change. This also handles components contained entirely in $A_{j-1}$. Apply the affine bundle construction to the resolved variety with divisor pulled back. This gives $C\simeq H^j(U,D)$ for a smooth affine $U$ and a simple normal crossings divisor $D$. We may treat separate connected components. For effectivity, enumerate closed projective models in $A_j\times\PP^a$ with an inverse morphism over the open, checking the identities on finite charts, smoothness, and transversality of the reduced boundary components. Resolution of pairs in characteristic zero guarantees termination. All induced Betti matrices can be computed as in \Cref{sec:top}.

\paragraph{Replacing a relative pair by an absolute variety.}
We spell out the suspension of \cite[Lemma 4.1, equation (4)]{LL}, including its maps. For the components $D_i$, $1\le i\le c$, let $s_i$ be the canonical section of $\cO(D_i)$. Form the affine variety $Z$ over $U$ with equations
\[
                u_i v_i=s_i,\qquad u_i\in\A^1,\quad v_i\in\cO(D_i).
\]
Affine charts, transition functions and sections can be computed from local divisor equations. Equivalently on the affine base one can use the finitely generated projective modules of the line bundles to give an affine embedding. Smoothness follows from independent fiber derivatives except where both variables vanish, and from normal crossings for those remaining rows. Write $Z_D$ for the preimage of $D$, $Z^\circ$ for the locus of invertible $u_i$, and $\epsilon=\prod_i(1-\tau_i^*)$, where $\tau_i$ resets the $i$th pair to $(1,s_i)$. These commuting retractions give
\begin{align*}
 \epsilon H^*(Z)&\ \longleftarrow\ \epsilon H^*(Z,Z_D)
 \ \longrightarrow\ \epsilon H^*(Z^\circ,Z^\circ\cap Z_D),\\
             H^j(U,D)(-c)&\ \simeq\ \epsilon H^{j+c}(Z).
\end{align*}
For the left arrow, on any nonempty intersection of the inverse images of $D_i$, choose one of its indices. In that factor contract $u_i v_i=0$ to the origin and move to $(1,0)$. Thus $\tau_i$ is homotopic to the identity there. The finite closed-cover spectral sequence shows that $\epsilon$ annihilates cohomology of $Z_D$. For the right arrow compare the two relative complexes after ordinary derived pushforward to $U$. They agree off $D$. Near a point of $D$ choose a small polydisk with vanishing $s_i$ as distinct coordinates. Scale those coordinates by $t^2$ down to zero, scaling their two factors by $t$ on the full preimage. On the open preimage keep every $u_i$ fixed and solve for $v_i$. In nonvanishing factors do the latter on both preimages. Each homotopy ends in the corresponding boundary and preserves it, giving zero relative stalks. Finally the open pair is $(U,D)\times\G_m^c$. The projector selects the top torus class by K\"unneth. These maps of pairs, projectors and cross products compute the displayed isomorphism in mixed Hodge structures with explicit Betti matrices, including $c=0$.

\subsection{Actual period data and extraction of the group}

Let $Z$ be smooth affine, and fix a degree $q$ with Betti number $a>0$. Use the preceding homology computation to choose cycles and their dual cohomology basis. Enumerate closed regular algebraic $q$-forms by polynomial representatives in an affine embedding, testing closedness in the module of differentials. Affineness and the algebraic de Rham theorem \cite[Theorem 1]{Groth} ensure that some $a$-tuple pairs invertibly with the cycles. We explain how to supply the entries of the pairing as finite integral data.

Use piecewise linear approximation in the ambient real affine space followed by local nearest-point projection, as in \cite[proof of Lemma 10.3]{EZ} and \cite[\S6.3]{KZ}. On a compact neighborhood of the finitely many chains the smooth closed algebraic submanifold has a tube with a unique nearest point and nonsingular normal-coordinate map. This follows by the inverse function theorem and compactness. The projection is Nash there because its graph is semialgebraic by the minimizing condition and it is analytic by the normal-coordinate equations. Choose a common fine subdivision and interpolate the embedded vertices linearly. The segments from the original image to the interpolation lie inside the tube, so projection gives a compatible homotopy on all faces. These choices are effective. Enumerate subdivisions, checking on all segments unique minimization and nonsingularity of the normal-coordinate differential at the minimizer by real quantifier elimination. These conditions persist on a neighborhood by local invertibility and compactness of bounded sets of candidate minimizers. Thus the projected map extends analytically across each closed simplex. Its derivatives have semialgebraic graphs, for instance by implicit differentiation. Integrating the pulled-back forms gives finite sums of absolutely convergent semialgebraic integrals with algebraic data. In degree zero one simply evaluates functions.

By \Cref{sec:inputs} one can test the pairing determinant exactly. The first successful tuple gives a de Rham basis, and inverting the pairing matrix (rows indexed by cycles and columns by forms) gives the desired Betti-to-de Rham matrix. For several varieties compute the relation ideal \emph{jointly}, including the integral of $dz/z$ on the positively oriented unit circle for the Tate factor and forming the inverse of this period $\theta=2\pi i$ for the opposite twist by $\theta u=1$. Rational operations on the entries are handled by adding equations for inverses of nonzero quantities and eliminating the old coordinates. This works because evaluation on the enlarged list has kernel the extension to the graph of these rational operations, localized at the denominators.

By \eqref{eq:point} the resulting comparison locus $T$ of the direct sum with the Tate line is a right coset. In this and subsequent computations keep the inverse determinant coordinates. Find $P_0\in T(\kk)$ by enumeration, which terminates by the Nullstellensatz. Then $P_0^{-1}T$ is the joint Mumford--Tate group over $\kk$ in the chosen Betti basis. Use the computed projectors, twists and \eqref{eq:subquot} to restrict and take the quotient of this representation. Group elements preserve the indicated subobjects by Hodge functoriality. Adapted rational bases give the action by matrix blocks, and elimination gives equations for its image since the image of an algebraic group homomorphism is closed. This image is precisely $\MT(H^j(Y))_{\kk}$. One may recover rational equations by reduced Gr\"obner bases, since the subgroup descends to $\Q$. Return to the initial marking by the computed rational maps. This proves \Cref{prop:compute}.

For smooth projective $Y/F$ the first affine bundle alone is smooth affine. Enumerating forms over $F$ on that bundle already gives an $F$-de Rham basis pulled back from $Y$, by functorial comparison and invariance under affine bundles. In particular \Cref{prop:extract} can use this basis with no unknown transcendental change of coordinates.

\end{document}